\documentclass[11pt]{article}
\newcommand{\shorttitle}{Advice for projection search and Kashin coefficients}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage[scaled=.92]{helvet}

\usepackage[a4paper,textwidth=160mm,top=22mm,bottom=23mm,headheight=14pt,headsep=7mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{upquote}
\usepackage{booktabs,graphicx,enumitem}
\usepackage{xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,patterns,angles,quotes,fit,shapes.geometric}
\usepackage{caption,fancyvrb,fvextra}
\usepackage{titlesec,fancyhdr}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{Ink}{HTML}{152C41}
\definecolor{Ocean}{HTML}{155698}
\definecolor{Ember}{HTML}{BC4815}
\definecolor{Pine}{HTML}{00756D}
\definecolor{Rose}{HTML}{AB2941}
\definecolor{Mist}{HTML}{E6EEF4}
\definecolor{Slate}{HTML}{496071}
\hypersetup{colorlinks=true,linkcolor=Ocean,urlcolor=Ocean,citecolor=Pine,pdfauthor={Ivan Litvak}}
\color{Ink}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\sffamily\thepage}}
\titleformat{\section}{\sffamily\bfseries\Large\color{Ink}}{\textcolor{Pine}{\thesection}}{.65em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{Ink}}{\thesubsection}{.55em}{}
\titlespacing*{\section}{0pt}{2.3ex plus .4ex minus .2ex}{.9ex}
\titlespacing*{\subsection}{0pt}{1.8ex plus .35ex minus .3ex}{.6ex}
\newtheoremstyle{result}{8pt}{7pt}{\normalfont}{}{\sffamily\bfseries\color{Ocean}}{.}{.55em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\setlist{leftmargin=1.5em,topsep=3pt,itemsep=2pt,parsep=2pt}
\selectfont
\newcommand{\paperhead}[1]{\thispagestyle{opening}
{\raggedright\sffamily\bfseries\fontsize{22}{25}\selectfont #1\par}
\vspace{3pt}
{\large Ivan Litvak}\quad{\sffamily\small\color{Slate}Independent researcher and submitting contributor}\par
\vspace{2pt}\textcolor{Pine}{\rule{\linewidth}{1.1pt}}\par\vspace{2pt}}
\newcommand{\key}[1]{{\sffamily\bfseries\color{Pine}#1}}
\newcommand{\leanlabel}[1]{\par\smallskip{\sffamily\small\bfseries\color{Ocean}Lean 4\enspace\textbar\enspace #1}\par\nobreak}
\fvset{fontsize=\small,frame=leftline,framerule=1.2pt,rulecolor=\color{Ocean},framesep=5pt,xleftmargin=6pt,tabsize=2,formatcom=\color{Ink}}
\tikzset{every picture/.style={font=\sffamily\small,>=Latex,line cap=round,line join=round},
guide/.style={draw=Slate!45,thin},flow/.style={->,draw=Pine,line width=1.1pt},
tag/.style={font=\sffamily\bfseries\footnotesize,text=Slate}}

\DeclareUnicodeCharacter{2115}{\ensuremath{\mathbb{N}}}
\DeclareUnicodeCharacter{211D}{\ensuremath{\mathbb{R}}}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{2194}{\ensuremath{\leftrightarrow}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{2A05}{\ensuremath{\sqcap}}
\DeclareUnicodeCharacter{2A06}{\ensuremath{\sqcup}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2022}{\ensuremath{\bullet}}
\DeclareUnicodeCharacter{27EA}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27EB}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{2016}{\ensuremath{\Vert}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B2}{\ensuremath{\beta}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{03C3}{\ensuremath{\sigma}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{03B6}{\ensuremath{\zeta}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{03B7}{\ensuremath{\eta}}
\DeclareUnicodeCharacter{03BB}{\ensuremath{\lambda}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{03C6}{\ensuremath{\varphi}}
\DeclareUnicodeCharacter{207B}{\ensuremath{^{-}}}
\DeclareUnicodeCharacter{00B9}{\ensuremath{^{1}}}
\DeclareUnicodeCharacter{2119}{\ensuremath{\mathbb{P}}}
\DeclareUnicodeCharacter{1D53C}{\ensuremath{\mathbb{E}}}
\DeclareUnicodeCharacter{2080}{\ensuremath{_0}}
\DeclareUnicodeCharacter{2081}{\ensuremath{_1}}
\DeclareUnicodeCharacter{2082}{\ensuremath{_2}}
\DeclareUnicodeCharacter{2205}{\ensuremath{\emptyset}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{2211}{\ensuremath{\sum}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\usepackage{needspace}
\newenvironment{plate}{\par\smallskip\noindent\begin{minipage}{\linewidth}\centering}{\end{minipage}\par\smallskip}
\AtBeginEnvironment{Verbatim}{\needspace{5\baselineskip}}
\fvset{samepage=true}
\DeclareUnicodeCharacter{1DA0}{\textsuperscript{f}}
\DeclareUnicodeCharacter{03B8}{\ensuremath{\theta}}
\DeclareUnicodeCharacter{03A9}{\ensuremath{\Omega}}
\DeclareUnicodeCharacter{03B9}{\ensuremath{\iota}}
\DeclareUnicodeCharacter{21D2}{\ensuremath{\Rightarrow}}
\DeclareUnicodeCharacter{2209}{\ensuremath{\notin}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\DeclareUnicodeCharacter{2228}{\ensuremath{\vee}}
\DeclareUnicodeCharacter{230A}{\ensuremath{\lfloor}}
\DeclareUnicodeCharacter{230B}{\ensuremath{\rfloor}}
\DeclareUnicodeCharacter{03BC}{\ensuremath{\mu}}
\DeclareUnicodeCharacter{1D62}{\ensuremath{{}_i}}
\DeclareUnicodeCharacter{2097}{\ensuremath{{}_l}}
\DeclareUnicodeCharacter{2083}{\ensuremath{{}_3}}
\DeclareUnicodeCharacter{209A}{\ensuremath{{}_p}}
\newcommand{\R}{\mathbb R}

\newcommand{\inn}[2]{\langle #1,#2\rangle}
\newcommand{\op}[1]{\lVert #1\rVert_{\rm op}}
\newcommand{\mx}[1]{\lVert #1\rVert_{\max}}
\newcommand{\clip}{\operatorname{clip}}
\newcommand{\Vol}{\operatorname{vol}}
\newcommand{\proj}{\operatorname{proj}}
\newcommand{\conv}{\operatorname{conv}}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\lean}[1]{\textcolor{Ocean}{\texttt{#1}}}
\newcommand{\stephead}[1]{\par\smallskip{\sffamily\bfseries\color{Pine}#1}\enspace}

\tikzset{
  axis/.style={-{Latex[length=1.7mm]},Slate,thin},
  shadebody/.style={fill=Ocean!9,draw=Ocean,thick},
  dot/.style={circle,inner sep=0pt,minimum size=5pt,fill=Ocean},
  square/.style={rectangle,inner sep=0pt,minimum size=5pt,fill=Ember},
  target/.style={diamond,inner sep=0pt,minimum size=7pt,fill=Pine},
  note/.style={font=\sffamily\footnotesize,align=center,text=Ink},
  word/.style={rectangle,rounded corners=1.1pt,inner sep=3pt,draw=Ocean,fill=Ocean!6},
  mass/.style={thick,draw=Ember,fill=Ember!15},
  link/.style={-{Latex[length=2.1mm]},Ocean,line width=.9pt}}
\newcommand{\entry}[1]{\textcolor{Pine}{\sffamily\bfseries #1}}

\DeclareUnicodeCharacter{0394}{\ensuremath{\Delta}}

\hypersetup{pdftitle={How many bits turn a convex search into one projection?}}
\begin{document}
\paperhead{How many bits turn a convex search\\ into one projection?}
\key{Abstract.}
A closed convex set in $\R^p$ contains a point in $[-A,A]^p$ within
distance $R$ of a specified start. An encoder sees the set. A decoder
receives a message and can ask for Euclidean projections. It must find
a point of the set in the twice larger cube.
With $K=\min\{p,R^2/A^2\}$ large, one projection costs
$\Theta(K\log(2+p/K))$ bits. For any fixed number of adaptive rounds
with $q$ simultaneous queries each, the same order governs the sum
of the message length and $\log_2 q$, even with randomization.
An integer correction records a successful query. For the converse
we construct convex hulls of balls whose radii decrease just enough
to keep future choices invisible to most queries.

With a shared $d\times N$ Parseval frame we encode a $d\times m$
matrix to operator error $\epsilon$ using $dm\log_2(1/\epsilon)+O(Nm)$
bits and at most one singular-value clipping at the decoder.
Rounding a lifted error keeps the largest coefficient within five
times the optimum for the original input at a fixed positive kernel
budget $B$. With a shared table we keep this comparison even when
the output budget is reduced to $(1-\epsilon)B$.

{\small\color{Slate}Ivan Litvak set the research task and provided resources.
Codex (GPT-6.3 Astra, Persistent and Light) developed proofs, checked
sources, formalized results in Lean and prepared the text and figures.
In roughly 40 minutes through the clean Lean build, the four agents used
842,971 uncached input and 221,130 output tokens.
This excludes earlier research and later editing.
No human mathematical review is claimed.
\par}
\section{What does the message buy?}
A projection returns the nearest feasible point to a query.
That point can have a coordinate which is too large.
Take the half-plane $C=\{(x,y):x+y\ge2\}$,
start at $x_0=(9/4,1/2)$ and ask for both coordinates to have
absolute value at most $2$. The point $(1,1)$ even fits in the unit
square, at distance less than $\sqrt2$ from the start.
Yet projecting $x_0$ gives $x_0$ back.

\begin{plate}
\begin{tikzpicture}[x=2.13cm,y=2.13cm]
\fill[Ocean!8] (0,2)--(2,0)--(2.72,0)--(2.72,2.24)--(0,2.24)--cycle;
\draw[Ocean,thick] (0,2)--(2,0);
\draw[Pine,dashed] (0,2)--(2,2)--(2,0);
\draw[Pine,thick] (0,1)--(1,1)--(1,0);
\draw[axis] (-.08,0)--(2.83,0) node[right] {$x$};
\draw[axis] (0,-.06)--(0,2.38) node[above] {$y$};
\foreach \i in {1,2}{
 \draw[Slate] (\i,.04)--(\i,-.04) node[below,font=\footnotesize] {$\i$};
 \draw[Slate] (.03,\i)--(-.03,\i) node[left,font=\footnotesize] {$\i$};}
\node[target] (z) at (1,1){};
\node[note,above left=1pt of z] {$(1,1)$};
\node[Ocean] at (1.74,1.7) {$C$};
\node[square] (start) at (2.25,.5){};
\node[below=3pt of start,Ember] {$x_0$};
\node[circle,inner sep=0pt,minimum size=5pt,fill=white,draw=Ink] (q) at (1.25,.5) {};
\node[note,below left=0pt of q] {$u$};
\draw[->,Ember,line width=1pt] (start)--(q);
\node[dot] (p) at (1.375,.625) {};
\draw[link] (q)--(p);
\draw[Ocean] (p)--(1.66,.91)--(1.91,.91);
\node[Ocean,note,anchor=south] at (1.76,.91) {$P_C(u)$};
\begin{scope}[shift={(3.29,.32)},x=1cm,y=1cm]
\node[anchor=west,tag] at (0,3.2) {ENCODER};
\node[note,anchor=west,align=left] at (0,2.74) {The first coordinate exceeds $2$.};
\draw[Ember,->,line width=1pt] (.16,2.34)--(.16,1.65);
\node[Ember,anchor=west] at (.4,2) {Send $k=(1,0)$.};
\node[anchor=west,tag] at (0,1.31) {DECODER};
\node[anchor=west] at (0,.83) {$u=x_0-k=(5/4,1/2)$};
\node[anchor=west,Ocean] at (0,.31) {$P_C(u)=(11/8,5/8)$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Only the positive quadrant is shown. Moving left by one
takes the query just outside $C$. The projection adds $1/8$ to each
coordinate, reaching the dashed square within $C$.}
\label{fig:first}
\end{plate}

The encoder can try many such moves. The decoder only needs the final
displacement and a single call to the projector. Could a completely
different use of that call need far fewer bits?

\clearpage
\section{A price for advice and parallel queries}\label{sec:trade}
Fix a dimension $p\ge1$, a tolerance $A>0$ and a radius $R\ge0$.
The start $x_0\in\R^p$ is public. The unknown nonempty closed convex set
$C\subseteq\R^p$ satisfies the promise
\begin{equation}
  \exists z\in C,\qquad \|z\|_\infty\le A,\qquad \|z-x_0\|_2\le R .
  \label{eq:promise}
\end{equation}
The encoder knows $C$ and sends one of $M\ge1$ messages.
In each of $t\ge1$ rounds the decoder specifies $q\ge1$ points using
the message and all earlier replies. For each query $u$ it receives the
exact vector $P_C(u)$ minimizing $\|x-u\|_2$ over $x\in C$.
It may output any function of the transcript. Success means
$y\in C$ and $\|y\|_\infty\le2A$. Unused queries can be repeated.

The start gives a squared distance budget $R^2$. Starting instead at
the origin always costs at most $pA^2$. In units of $A^2$ the cheaper
budget, and the logarithmic cost of describing where it was spent, are
\[
 K=\min\{p,R^2/A^2\},\qquad H(p,K)=K\log(2+p/K)\quad(K>0).
\]
Throughout, $\log$ is natural and $\log_2$ counts bits.

\begin{theorem}[Advice and parallelism]\label{thm:access}
For $K\ge1$, $\log(Mq)\ge 4H(p,K)$ suffices for deterministic
success in a single round for all instances of~\eqref{eq:promise}.

Conversely, let $n=t+1$ and $K\ge[4n(4n+1)]^2$.
If a randomized protocol succeeds with probability at least $2/3$
for every start and every compact convex instance with
$x_0\in\operatorname{int}C$, then
\begin{equation}
        H(p,K)\le C_t\{1+\log(Mq)\}.
        \label{eq:lower}
\end{equation}
Here $C_t$ depends only on $t$ and is given in~\eqref{eq:cost}.
\end{theorem}

\leanlabel{The necessity statement in Advice.Tradeoff}
{\fvset{fontsize=\footnotesize}
\begin{Verbatim}
theorem advice_lower (ht : 1 ≤ t) (hQ : 1 ≤ Q) (hA : 0 < A) (hR : 0 ≤ R)
    (hK : (reach t : ℝ)^2 ≤ Upper.K ι R A)
    (μ : Measure Ω) [IsProbabilityMeasure μ]
    (dec : Upper.E ι → Ω → M → Decoder (Upper.E ι) t Q)
    (enc : Upper.E ι → Set (Upper.E ι) → Ω → M)
    (hsucc : ∀ x₀ C, IsCompact C → Convex ℝ C → x₀ ∈ interior C →
      (∃ z, Upper.Witness C x₀ R A z) →
      MeasurableSet (success_event A dec enc x₀ C) ∧
        (2 : ℝ)/3 ≤ μ.real (success_event A dec enc x₀ C)) :
    H (Fintype.card ι) (Upper.K ι R A) ≤
      C t * (1+Real.log ((Fintype.card M * Q : ℕ) : ℝ)) := by
\end{Verbatim}
}
The finite types \lean{ι} and \lean{M} index coordinates and messages.
\lean{Q} is the batch size $q$. The encoder sees the set. Its absence
from the arguments of \lean{dec} is essential. Both maps may use the
same random seed, independent of the instance. Only the success events
have to be measurable.

\stephead{Reading the bound.}
With $b$ fixed bits, $M=2^b$. For fixed $t$ and sufficiently large
$K$, every protocol pays $b+\log_2 q\gtrsim_t H(p,K)$.
Every pair above a constant multiple of $H$ works, already with $t=1$.
One projection therefore needs order $p$ bits when $K=p$,
and order $K\log(p/K)$ when $K\ll p$.
The theorem makes no claim of sharp dependence on the number of rounds.

\clearpage
\section{Why an integer displacement suffices}\label{sec:search}
Choose $b=x_0$ if $R^2\le pA^2$ and $b=0$ otherwise.
For every witness $z$ in~\eqref{eq:promise}, $\|b-z\|_2^2\le KA^2$.
Start an integer vector $k$ at zero. At each call form
\[
           u=b-\Delta k,\qquad x=O(u).
\]
If $x$ fits the $2A$ cube, return $k$. Otherwise pick a coordinate $i$
with $|x_i|>2A$ and add $\operatorname{sign}(x_i)e_i$ to $k$.
For exact projections take $O=P_C$ and $\Delta=A$.

\begin{plate}
\begin{tikzpicture}
\foreach \i/\nm/\v/\c in {0/{query $u$}/{(0,0)}/Ocean,1/{shift left}/{(1,0)}/Ember,2/{shift up}/{(1,-1)}/Ember,3/{shift left}/{(2,-1)}/Pine}{
  \begin{scope}[shift={({3.8*\i},0)}]
  \node[tag] at (1.37,2.15) {\nm};
  \foreach \a in {0,1,2}{\draw[guide] ({.56+.81*\a},.5)--++(0,1.13);}
  \foreach \a in {0,1}{\draw[guide] (.4,{.67+.78*\a})--++(1.94,0);}
  \node[\c] at (1.37,.05) {$k=\v$};
  \end{scope}}
\foreach \i/\x/\y in {0/2.18/.67,1/1.37/.67,2/1.37/1.45,3/.56/1.45}{
  \begin{scope}[shift={({3.8*\i},0)}]
  \node[circle,fill=white,draw=Ocean,inner sep=1.7pt] at (2.18,.67) {};
  \ifnum\i>0 \draw[Ember,thick,->] (2.18,.67)--(1.37,.67);\fi
  \ifnum\i>1 \draw[Ember,thick,->] (1.37,.67)--(1.37,1.45);\fi
  \ifnum\i>2 \draw[Ember,thick,->] (1.37,1.45)--(.56,1.45);\fi
  \ifnum\i=3 \node[target] at (\x,\y) {};
  \else \node[dot] at (\x,\y) {}; \fi
  \end{scope}}
\draw[flow] (2.18,-.27) to[bend right=9] node[fill=white,midway,below,note] {decoder jumps to $b-\Delta(2,-1)$} (11.96,-.27);
\end{tikzpicture}
\captionof{figure}{The first two coordinates of a search with $A=1$, $C=\R^6$,
$R=\sqrt6$ and start $(3.1,-2.1,0,0,0,0)$. The witness
$(1,-1,0,0,0,0)$ lies within $R$. Correcting positive, negative
and positive violations gives the three arrows.}
\end{plate}

\begin{lemma}[Cost of a correction]\label{lem:budget}
The exact search returns a vector of $\ell_1$ norm at most $\lfloor K\rfloor$
after at most $1+\lfloor K\rfloor$ calls.
For a fixed map $O$ taking values in $C$ with
$\|O(u)-P_C(u)\|_\infty\le A/4$ on visited queries, use $\Delta=A/2$.
The same conclusions hold with $2K$ in place of $K$.
\end{lemma}

\begin{proof}
Moving $u$ can increase its distance to the feasible set.
What matters is how much worse the witness $z$ is than the nearest
point, measured by squared distance. Define
\[
   V(u)=\|u-z\|_2^2-\dist(u,C)^2,\qquad 0\le V(b)\le KA^2 .
\]
In fact $V$ is nonnegative everywhere. For $p_u=P_C(u)$ the supporting
inequality $\inn{u-p_u}{w-p_u}\le0$ holds for every $w\in C$.
Expand $\|(u-p_u)+(p_u-w-h)\|_2^2$ and discard the last squared term.
Minimizing over $w$ yields
\[
  \dist(u-h,C)^2\ge\dist(u,C)^2-2\inn{u-p_u}{h}.
\]
Subtract this from the expansion of $\|u-h-z\|_2^2$ to get
\begin{equation}
   V(u-h)\le V(u)-2\inn{p_u-z}{h}+\|h\|_2^2 .
   \label{eq:drop}
\end{equation}
Take $h=\Delta\operatorname{sign}(x_i)e_i$.
In the exact case the signed gap from $z_i$ exceeds $A$, so $V$ falls
by at least $2A^2-A^2=A^2$. With inexact replies the gap for $p_u$
exceeds $3A/4$, giving a drop of at least $A^2/2$.
Every correction increases $\|k\|_1$ by at most one.
The budget bounds the number of corrections. One last call confirms
success.
\end{proof}

\stephead{Connection with mirror descent.}
The count of exact corrections is also a direct specialization of
Orabona, Crammer and Cesa-Bianchi~\cite[Lemma~1]{omd}.
On $C$ take the fixed regularizer $\|x-b\|_2^2/2$ and give the learner
the signed coordinate costs $A\operatorname{sign}(x_i)e_i$.
Minimizing the regularizer plus all past linear costs gives
$P_C(b-Ak)$. Each violation has linear loss gap above $A^2$ against
$z$, whereas the quadratic error term is $A^2/2$.
The message exploits the integer form of this particular sequence
of costs. Inequality~\eqref{eq:drop} also covers the inaccurate replies.

\clearpage
\subsection{Where the logarithm comes from}
A sequence of $s$ signed coordinate changes has $(2p)^s$ possible
histories. A message can describe the final displacement much more
economically. The positive and negative parts of $k$ occupy $2p$
nonnegative integer bins. Add a slack bin to bring their sum to $s$.
Thus the number of distinct vectors with $\|k\|_1\le s$ is at most
\begin{equation}
                G(p,s)=\binom{2p+s}{s}.
                \label{eq:grid}
\end{equation}
Some bin fillings include both signs of the same coordinate.
Counting these too only increases the upper bound.

\begin{plate}
\begin{tikzpicture}
\node[tag,anchor=west] at (0,2.05) {HISTORIES};
\foreach \r/\a/\b/\c in {0/{+1}/{+1}/{-2},1/{+1}/{-2}/{+1},2/{-2}/{+1}/{+1}}{
 \foreach \x/\v in {0/\a,1/\b,2/\c}{
  \node[word,font=\footnotesize,minimum width=.7cm] at ({.45+.89*\x},{1.46-.61*\r}) {$\v$};}
 \draw[->,Slate] (2.86,{1.46-.61*\r})--(3.78,.85);}
\node[text=Ember] at (4.93,.85) {$k=(2,-1)$};
\draw[flow] (6.12,.85)--(6.8,.85);
\node[tag] at (8.67,2.05) {ONE INDEX};

\foreach \i in {0,...,5}{
  \foreach \j in {0,1}{
  \pgfmathtruncatemacro{\id}{6*\j+\i+1}
  \pgfmathsetmacro{\xx}{7+.55*\i}
  \pgfmathsetmacro{\yy}{.85-.55*\j}
  \ifnum\id=8\fill[Pine!18] (\xx,\yy) rectangle ++(.55,.55);\fi
  \draw[Slate!70] (\xx,\yy) rectangle ++(.55,.55);
  \node[note] at ({\xx+.275},{\yy+.275}) {\id};}}
\draw[flow] (10.55,.85)--(11.16,.85);
\node[tag] at (12.76,2.05) {BATCH 2};
\foreach \i in {7,8,9,10,11,12}{
  \pgfmathtruncatemacro{\a}{mod(\i-7,3)}
  \pgfmathtruncatemacro{\b}{int((\i-7)/3)}
  \node[word,minimum width=.78cm] at ({12.72+(\a-1)*.96},{1.18-.65*\b}) {$u_{\i}$};}
\node[target] at (12.72,1.61) {};
\end{tikzpicture}
\captionof{figure}{Three histories end at one displacement.
Here a signed number denotes a coordinate to change.
The first two rows of a numbering with six queries per batch
put index $8$ in the second batch. The decoder tests every reply in that batch.}
\label{fig:packet}
\end{plate}

\begin{proof}[Proof of sufficiency in Theorem~\ref{thm:access}]
Use $s=\lfloor K\rfloor$ and put the possible displacements into an
$M$ by $q$ array. Each slot specifies the query $b-Ak$. Fill unused slots
by repetitions. The encoder sends the row containing its successful
query. Every reply is in $C$, so the decoder can safely return the first
reply that fits the cube. This succeeds whenever $Mq\ge G(p,s)$.

For $K\ge1$ we have $K/2\le s\le K$. The elementary binomial
bound $\binom{v}{s}\le(ev/s)^s$ follows by taking the $s$th term
of $(1+s/v)^v\le e^s$. It gives
\[
 \log G(p,s)\le s\log\!\big(e(1+2p/s)\big)
      \le4K\log(2+p/K).
\]
For the last step use $e(1+4u)\le(2+u)^4$ for $u\ge0$.
This proves the claimed sufficient condition.
\end{proof}

The same row construction with $s=\lfloor2K\rfloor$ works for a
deterministic approximate projector satisfying Lemma~\ref{lem:budget}
on the search path and returning feasible points on the whole batch.
For $K<1$ the exact search takes no step. Indeed $R<A$,
and nonexpansiveness gives $\|P_C(x_0)-z\|_2\le R$.

\leanlabel{The success certificate in Advice.Upper}
\begin{Verbatim}
def Success (C : Set (E ι)) (O : E ι → E ι) (b : E ι) (A Δ : ℝ) (n : ℕ) :=
  ∃ k, encode O b A Δ n = some k ∧ mass k ≤ n ∧
    decode O b Δ k ∈ C ∧ Box (2*A) (decode O b Δ k)
\end{Verbatim}
The encoder can cap the search at the proven budget. Failure then
certifies that the promised smaller cube contains no witness within
the specified radius. We will use this implication to choose a scale.

\clearpage
\section{How can an exact vector reply hide anything?}\label{sec:count}
A reply may contain infinitely many bits. We will simulate the entire
vector using only a prefix of a word, with few exceptions.

Each word $x=(x_0,\ldots,x_t)$ over $L$ letters in $J$ specifies a
projector $P_x$ and a set $G_x$ of successful outputs. All starts are
the same. In round $j$, starting at zero, simulate $P_x$ by $S_{x,j}$
using only $x_0,\ldots,x_j$. Assume two bounds for an integer $\ell$.

\begin{enumerate}
\item For each fixed $j,u$ there are lists $B_{j,u,k}\subseteq J$
of size at most $\ell$ such that
\[
 P_x(u)\ne S_{x,j}(u)\quad\Longrightarrow\quad
 x_k\in B_{j,u,k}\ \text{for some } j\le k\le t .
\]
\item Each fixed output $y$ determines a list of at most $\ell$
letters containing $x_t$ whenever $y\in G_x$.
\end{enumerate}

\begin{plate}
\begin{tikzpicture}
\foreach \i/\la in {0/{before round 0},1/{before round 1},2/{before output}}{
  \pgfmathsetmacro{\xx}{5.03*\i}
  \node[tag] at ({\xx+1.72},2.73) {\la};
  \foreach \j in {0,...,2}{
    \pgfmathsetmacro{\x}{\xx+.56+1.17*\j}
    \ifnum\j<\i
      \node[word,fill=Ocean!12,minimum height=.68cm,minimum width=.89cm] at (\x,1.98) {$x_\j$};
    \else
      \node[draw=Ember,densely dashed,fill=Ember!5,minimum height=.68cm,minimum width=.89cm] at (\x,1.98) {$?$};
    \fi}
  \ifnum\i<2
   \foreach \k in {0,1,2}{
    \draw[Ocean,->] ({\xx+1.12+.6*\k},1.36)--++(0,-.43);
    \node[dot] at ({\xx+1.12+.6*\k},.74) {};}
   \node[note] at ({\xx+1.72},.26) {batch chosen};
   \draw[flow] ({\xx+3.43},1.15)--++(1.49,0)
     node[midway,above,note] {$S_{x,\i}$};
  \else
   \node[target] at ({\xx+1.72},.94) {};
   \node[note] at ({\xx+1.72},.34) {test $x_2$ against the output list};
  \fi}
\end{tikzpicture}
\captionof{figure}{Two simulated rounds at a fixed seed and message.
Blue cells show which letters can affect the next batch.
The last letter is still hidden when the decoder chooses its output.}
\label{fig:rounds}
\end{plate}

\begin{lemma}[Counting adaptive transcripts]\label{lem:count}
Under these two properties, success probability at least $2/3$ on each
word implies
\[
             2L\le 3M\ell\,[1+tq(t+1)].
\]
\end{lemma}
\begin{proof}
Fix the random seed and \emph{one candidate message}. Run the simulated
decoder on a uniform word. A query in round $j$ depends only on letters
strictly before $j$. For each $k\ge j$ freeze all letters except $x_k$.
The query stays fixed. At most $\ell$ of the $L$ values of $x_k$ can
hit its list. The union bound over all query slots and letters gives
probability at most $tq(t+1)\ell/L$ of any discrepancy.

Until the first discrepancy, the real and simulated transcripts agree
by induction. If none occurs, the real output equals the simulated one.
Fixing the first $t$ letters then leaves at most $\ell$ successful choices
for the last. Thus the successful fraction for this message is at most
$[1+tq(t+1)]\ell/L$.
Take the union over messages \emph{before} averaging over seeds. This
allows the encoder to choose a message using the entire word and seed.
The resulting upper bound must be at least $2/3$.
\end{proof}

\stephead{Why fixing the message matters.}
The true message might reveal the last letter immediately.
Counting for \emph{all} messages bounds the sum of actual success
indicators at each seed. Only this sum is integrated. No measurability
of the simulation or lists is needed.

\leanlabel{The allowed decoder in Advice.Play}
\begin{Verbatim}
structure Decoder (E : Type) (t Q : ℕ) where
  ask : (j : Fin t) → (Fin j.val → Fin Q → E) → Fin Q → E
  output : (Fin t → Fin Q → E) → E
\end{Verbatim}
In round $j$, \lean{ask} sees only the $j$ earlier batches of answers.

\clearpage
\section{A convex set that reveals one letter at a time}\label{sec:body}
We now build the lists of Lemma~\ref{lem:count}.
An intermediate centre should have a coordinate too large for the
decoder to use it. A later centre must cancel that coordinate without
undoing the earlier information. This leads to a pair of vectors.
The first creates a peak and the second removes it. Their sum has
small entries. Crucially, the two families are orthogonal even when
their letters differ.

\subsection{Encoding one letter in a pair}
Use $n=t+1$ disjoint groups of coordinates, called slots.
Within each slot lay out $s\ge1$ rows of $g$ cells. A letter
$i\in J$ specifies a string $f_i\in\{1,\ldots,g\}^s$, choosing one
cell per row. We will arrange that two different letters agree on
at most $s/D$ rows. Here are the constants used in the construction.
\begin{equation}
 \begin{aligned}
     d&=4n, & w&=4d^2, & m_0&=2n^2, & D&=w m_0^2,\\
     r&=A\sqrt{s}, & c&=r/m_0 .
 \end{aligned} \label{eq:constants}
\end{equation}
Each cell has a single peak coordinate and a block of $w$ further
coordinates. In slot $k$ let $V_k(i)$ have value $A$ on the $s$
selected peak coordinates and $W_k(i)$ have value $A$ on the $ws$
selected block coordinates. Entries elsewhere are zero. Use the pair
\begin{equation}
    U_k^+(i)=dV_k(i)+\tfrac12 W_k(i),\qquad
    U_k^-(i)=-dV_k(i)+\tfrac12 W_k(i).
    \label{eq:pair}
\end{equation}

\begin{plate}
\begin{tikzpicture}
\begin{scope}
\node[tag] at (1.6,2.92) {ONE LETTER};
\foreach \r/\pos in {0/2,1/0,2/3,3/1}{
  \foreach \j in {0,...,3}{
   \pgfmathsetmacro{\x}{.07+.82*\j}
   \pgfmathsetmacro{\y}{1.99-.58*\r}
   \ifnum\r=2\ifnum\j=3\fill[Pine!12] (\x,\y) rectangle ++(.71,.46);\fi\fi
   \draw[guide] (\x,\y) rectangle ++(.71,.46);
   \ifnum\j=\pos
    \fill[Ember] ({\x+.08},{\y+.08}) rectangle ++(.10,.3);
    \foreach \a in {0,...,3}{
     \fill[Ocean!80] ({\x+.27+.095*\a},{\y+.08}) rectangle ++(.06,.3);}
   \fi}}
 \draw[flow] (3.36,1.05)--(4.13,1.05);
\end{scope}
\foreach \sh/\name/\sg/\clr in {4.4/{U^+}/1/Ocean,7.95/{U^-}/-1/Ocean,11.5/{W}/0/Pine}{
 \begin{scope}[shift={(\sh,0)}]
 \node[tag] at (1.2,2.92) {$\name$};
 \draw[guide] (-.04,1.13)--(2.6,1.13);
 \ifnum\sg=0
   \node[note] at (.19,.79) {$0$};
   \def\bh{.62}
 \else
   \fill[Ember] (.08,1.13) rectangle ++(.28,{.93*\sg});
   \node[note,anchor=west] at (.38,{1.18+.87*\sg})
    {\ifnum\sg=1 $dA$\else $-dA$\fi};
   \def\bh{.31}
 \fi
 \foreach \a in {0,...,6}{
   \fill[\clr!80] ({.69+.264*\a},1.13) rectangle ++(.17,\bh);}
 \node[note] at (1.56,.82) {$w$ entries};
 \node[note] at (1.68,{1.36+\bh}) {\ifnum\sg=0 $A$\else $A/2$\fi};
 \end{scope}}
\node at (7.43,1.13) {$+$};
\node at (10.98,1.13) {$=$};
\end{tikzpicture}
\captionof{figure}{Read one selected cell across the equation.
The orange peak cancels while every blue entry doubles. Bar heights
are schematic. The ratio $w=4d^2$ is dictated by orthogonality.}
\label{fig:pair}
\end{plate}

If $i$ and $i'$ coincide in $a$ rows, their opposite-sign inner
product in a slot is $aA^2(-d^2+w/4)=0$. For equal signs the
inner product is $2d^2a A^2$. In particular, within each fixed slot
and sign the dictionary $v_i=U_k^\pm(i)$ satisfies
\begin{equation}
  2\|v_i\|_2^2=Dc^2,\qquad
  2\inn{v_i}{v_{i'}}\le c^2\quad(i\ne i').
  \label{eq:gram}
\end{equation}
Vectors from different slots are orthogonal by their supports.
The first identity sets the scale of the vectors.
The second will bound how many letters can have a large inner product
with one query.

\stephead{One round in numbers.}
For $t=1$ the peak has height $8A$ and there are $256$ block
coordinates. On a single common row the two peaks contribute
$-64A^2$ to the cross product. The blocks contribute
$256(A/2)^2=64A^2$. The cancellation holds row by row, so it survives
any choice of the other rows.

\clearpage
\subsection{Why later balls have smaller radii}\label{sec:radii}
Use $s$ more coordinates, disjoint from every slot. Let $V_*$ have
value $A$ there and zero elsewhere. Place the public start at $b=dV_*$.
For a given word $x$, suppress the arguments $x_k$ in $U_k^\pm,W_k$.
The remaining centres are
\begin{equation}
    v_j=\sum_{k<j}W_k+U_j^+\quad(0\le j<t),\qquad
    v_t=\sum_{k=0}^t W_k .
    \label{eq:centres}
\end{equation}
An intermediate centre contains a single unfinished pair.
To get to a later centre one adds its missing $U_j^-$ and then
the required terms from later slots. Every such term is orthogonal
to all centres through $v_j$, even if its own letter is changed.

\begin{plate}
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \j/\y/\v/\rad in {0/2.64/{b}/{r},1/1.83/{v_0}/{r},2/1.02/{v_1}/{2r/3},3/.21/{v_2}/{r/3}}{
 \node at (.34,\y) {$\v$};
 \node at (8.16,\y) {$\rad$};
 \draw[Slate!30] (.94,{\y-.39})--(8.87,{\y-.39});}
\foreach \x/\lab in {1.47/{root},3.12/{slot 0},4.91/{slot 1},6.65/{slot 2},8.16/{radius}}{
 \node[tag] at (\x,3.33) {\lab};}
\node[mass,minimum width=1.14cm] at (1.47,2.64) {$dV_*$};
\foreach \x/\y/\s in {3.12/1.83/0,4.91/1.02/1}{
  \node[mass,minimum width=1.14cm] at (\x,\y) {$U^+_\s$};}
\foreach \x/\y/\s in {3.12/1.02/0,3.12/.21/0,4.91/.21/1,6.65/.21/2}{
 \node[word,minimum width=1.14cm] at (\x,\y) {$W_\s$};}
\foreach \x/\y/\r/\v in {10.16/2.45/.62/b,11.37/1/.62/{v_0},12.92/1.84/.413/{v_1},14.1/.64/.207/{v_2}}{
 \draw[shadebody] (\x,\y) circle[radius=\r];
 \node[dot] at (\x,\y) {};
 \node[above right=2pt,Ocean] at (\x,\y) {$\v$};}
\draw[Slate,dashed] (9.684,2.053)--(10.894,.603);
\draw[Slate,dashed] (10.338,3.044)--(13.038,2.236);
\draw[Slate,dashed] (13.248,2.091)--(14.264,.766);
\draw[Slate,dashed] (11.382,.380)--(14.104,.433);
\node[note] at (12.07,-.22) {centres and radii, schematically};
\end{tikzpicture}
\captionof{figure}{The four centres for two rounds.
Each orange term puts a peak above $2A$. Only the bottom row
has all pairs complete. The balls decrease in radius along the slots,
allowing a supporting plane at an earlier ball to clear a later one.}
\label{fig:centres}
\end{plate}

Let $\mathbb B(v,\rho)$ denote a closed Euclidean ball. The instance is
\begin{equation}
 C_x=\conv\!\left(
 \mathbb B(b,r)\ \cup\
 \bigcup_{j=0}^t \mathbb B(v_j,\rho_j)\right),
 \qquad \rho_j=\frac{n-j}{n}\,r .
 \label{eq:body}
\end{equation}
It is compact and convex, with $b$ in its interior.
The terminal centre $v_t$ fits the $A$ cube by disjointness.
Each term $U_k^\pm$ has norm $\sqrt2\,dr$, so every centre has norm
at most $4ndr$. In particular
\[
       \|v_t-b\|_2\le (4n+1)dr .
\]
It will suffice to choose $s$ with $[(4n+1)d]^2s\le K$.

In round $j$ let $S_{x,j}$ project onto the hull in~\eqref{eq:body}
cut off after $v_j$. This depends only on $x_0,\ldots,x_j$.
The next omitted radius is smaller by $r/n$. A displacement that
advances a centre by at most $r/n$ in the unit normal direction
therefore leaves the supporting plane valid. This is the reason
for using a decreasing sequence of radii.

\stephead{The two-round case.}
After the hull through $v_0$ has been exposed, the change to $v_1$
is $U_0^-+U_1^+$. The change to $v_2$ is
$U_0^-+U_1^++U_1^-+U_2^++U_2^-$. In both sums the missing partner
in slot $0$ is allowed to use \emph{any} letter and still annihilate
$v_0$. We will exploit this freedom to test a query before learning
which letter the first reply uses.

\clearpage
\section{Which letters can change a projection?}\label{sec:hide}
A fixed query $u$ may be very close to one of the exposed centres,
even if $\|u\|_2$ is enormous. A bound on $\inn{u}{v_i}$ relative to
$\|u\|_2$ would then be too weak. We need a list valid after subtracting
\emph{any} component perpendicular to the entire dictionary.

\begin{lemma}[One list for all such translations]\label{lem:cap}
Suppose $(v_i)_{i\in J}$ satisfies~\eqref{eq:gram}.
Put $i$ on the list for $u$ if there exists $a$ orthogonal to every
$v_j$ such that
\[
                   \inn{u}{v_i}>c\|u-a\|_2 .
\]
The list contains at most $D$ letters.
\end{lemma}

\begin{plate}
\begin{tikzpicture}
\begin{scope}
 \fill[Ocean!7] (.28,.33)--(4.71,.33)--(6.02,1.77)--(1.59,1.77)--cycle;
 \draw[Ocean!50] (.28,.33)--(4.71,.33)--(6.02,1.77)--(1.59,1.77)--cycle;
 \coordinate (o) at (1.51,.79);
 \coordinate (a) at (1.51,3.12);
 \coordinate (p) at (4.32,1.26);
 \coordinate (u) at (4.32,3.59);
 \draw[axis] (o)--(1.51,3.72);
 \draw[dashed,Slate] (u)--(p);
 \draw[thick,Ember,->] (o)--(u) node[above] {$u$};
 \draw[flow] (a)--(u) node[midway,above] {$u-a$};
 \draw[flow] (o)--(p) node[right] {$y$};
 \draw[Ocean,thick,->] (o)--(3.98,.54) node[right] {$v_i$};
 \fill[Ink] (a) circle[radius=1.5pt] node[left] {$a$};
 \node[below,tag] at (3,.22) {dictionary span};
\end{scope}
\begin{scope}[shift={(10.1,1.77)}]
 \draw[guide] (0,0) circle[radius=1.72];
 \fill[Pine!9] (0,0)--(-36:1.72) arc[start angle=-36,end angle=36,radius=1.72]--cycle;
 \draw[Pine,dashed] (-36:1.72)--(0,0)--(36:1.72);
 \draw[flow] (0,0)--(2.31,0) node[right] {$y$};
 \foreach \angle in {-104,-65,65,121,174}{\draw[Slate!75,->] (0,0)--(\angle:1.72);}
 \foreach \angle in {-21,13}{\draw[Ocean,line width=1.1pt,->] (0,0)--(\angle:1.72);}
 \node[note,anchor=west] at (2.16,1.01) {large\\inner product};
 \draw[Ocean] (1.59,.39)--(2,.81)--(2.14,.81);
 \node[tag,below] at (0,-1.78) {list test};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Projecting $u$ into the span gives the shortest residual
$y$. The allowed translations leave every inner product with a dictionary
vector unchanged. The angular sketch shows the test, without prescribing the
angles of the high-dimensional dictionary.}
\end{plate}

\begin{proof}
Choose a witnessing translation for each listed letter and take one
with smallest residual norm. Let $y$ be that residual.
For every listed $i$ we have $\inn{y}{v_i}>c\|y\|_2$.
Indeed, the left side is unchanged and the right side has only decreased.
One can equally take the orthogonal projection of $u$ onto the span.

If there are $l>0$ listed letters, sum their vectors to get $w'$.
By Cauchy--Schwarz and then~\eqref{eq:gram},
\[
       l^2c^2<\|w'\|_2^2
       \le \tfrac12 lDc^2+\tfrac12 l(l-1)c^2 .
\]
This implies $l\le D$.
\end{proof}

Use the lemma twice in each slot, once per sign, and take the union.
The resulting list $B_{u,k}$ has size at most $2D$. If $i$ is absent,
then for either sign and every $a$ perpendicular to that sign's dictionary,
\begin{equation}
       \inn{u-a}{U_k^\pm(i)}\le c\|u-a\|_2 .
       \label{eq:nonhit}
\end{equation}
In particular the list depends only on the query and the fixed dictionaries.
It can be used for every possible exposed prefix.

\clearpage
\subsection{A supporting plane with room to spare}
Let $C'$ be the truncated hull in round $j$ and $p'=P_{C'}(u)$.
For $u\in C'$ the two projections are both $u$. Otherwise write
$\nu=(u-p')/\|u-p'\|_2$.
At its contact with a supporting plane normal to $\nu$, a ball with
centre $v$ and radius $\rho$ reaches height $\inn{\nu}{v}+\rho$.

\begin{plate}
\begin{tikzpicture}
 \fill[Ocean!5] (.28,.12) rectangle (13.9,2.65);
 \draw[Slate,thick] (.28,2.65)--(13.9,2.65);
 \node[note,anchor=south east] at (13.9,2.74) {supporting plane at $p'$};
 \draw[shadebody] (2.04,1.65) circle[radius=1];
 \draw[shadebody] (5.68,1.95) circle[radius=.70];
 \draw[Ocean,thin] (2.04,1.65)--(2.04,2.65);
 \draw[Ocean,thin] (5.68,1.95)--(5.68,2.65);
 \node[dot,label=below:{$v$}] at (2.04,1.65) {};
 \node[dot,label=below:{$v'$}] at (5.68,1.95) {};
 \draw[Slate,dashed] (2.04,1.65)--(5.68,1.95);
 \node[target] at (4.12,2.65) {};
 \draw[flow] (4.12,2.65)--(4.12,3.99) node[above] {$u$};
 \node[Pine,right] at (4.12,3.38) {$\nu$};
 \node[above left] at (4.1,2.65) {$p'$};
 \node[below,note] at (3.95,.56) {exposed balls at contact};
 \draw[Ember,dashed] (8.15,1.42)--(13.43,1.42);
 \draw[Ember,dashed] (8.15,1.99)--(13.43,1.99);
 \draw[Ember,thick] (8.81,1.42)--(8.81,2.54) node[left,midway,fill=Ocean!5,inner sep=1pt] {$\rho_j$};
 \node[square,label=below:{$v_j$}] at (8.81,1.42) {};
 \draw[Ember,->] (8.81,1.42)--(11.48,1.99);
 \draw[Pine,fill=Pine!11] (11.48,1.99) circle[radius=.48];
 \node[target,label=below:{$v_i$}] at (11.48,1.99) {};
 \draw[Ember,<->] (12.45,1.42)--(12.45,1.99) node[right,note,midway] {$\le r/n$};
 \node[note] at (10.56,.37) {later centre, smaller radius};
\end{tikzpicture}
\captionof{figure}{Left, any contact point on the exposed face is a mixture
of contacts with balls. Right, the later centre can move toward the plane.
Losing at least $r/n$ of radius offsets its entire allowed advance.}
\label{fig:support}
\end{plate}

\begin{lemma}[Identical replies]\label{lem:identical}
If $x_k\notin B_{u,k}$ for every $k\ge j$, then $P_{C_x}(u)=p'$.
\end{lemma}
\begin{proof}
The projection inequality puts the whole truncated hull below the
plane $\inn{\nu}{y}=\inn{\nu}{p'}$.
Express $p'$ as a convex combination of points in the exposed balls.
Every point of positive weight must attain the supporting height.
In its ball the only such point is the centre plus the radius times
$\nu$, by equality in Cauchy--Schwarz. Hence
\[
       p'=a+\bar\rho\,\nu,\qquad
       u-a=(\|u-p'\|_2+\bar\rho)\nu ,
\]
where $a$ is a convex combination of exposed centres and $\bar\rho$
is the corresponding average radius. The multiplier is positive.

For $i>j$, each term of $v_i-v_j$ is perpendicular to all those
centres for \emph{every} letter of its dictionary. This includes
$U_j^-$ by~\eqref{eq:pair}. Apply~\eqref{eq:nonhit} with this $a$ to each
of at most $2n$ terms, and divide by $\|u-a\|_2$.
The total advance is at most $2nc=r/n$. Thus
\[
 \inn{\nu}{v_i}+\rho_i
 \le \inn{\nu}{v_j}+r/n+\rho_i
 \le \inn{\nu}{v_j}+\rho_j
 \le \inn{\nu}{p'} .
\]
The supporting inequality holds on every omitted ball and therefore
on $C_x$. Since $p'$ still belongs to $C_x$, it is the full projection.
\end{proof}

This verifies the first property of Lemma~\ref{lem:count} with
$\ell=2D$. No bound on the query norm and no restriction on the
precision of a reply entered the argument.

\clearpage
\section{Why every small answer points to the last letter}\label{sec:test}
There is one loophole. A decoder may combine the replies in any way.
Even if its queries tell it little, perhaps a single clever output works
on most words. To exclude this we build a linear functional with the
same value at every centre.

Let $G=V_*+\sum_{k<t}V_k$. It covers all possible \emph{active} peaks
of this word except the last slot, where the pair is always complete.
The start and each intermediate centre have exactly one such peak
group. The terminal centre has none. To compensate, give the entire
last block a separate weight. Put
\[
                      F=4dG+W_t .
\]
Since $\|W_t\|_2^2=4d^2r^2$, every centre $v$ in~\eqref{eq:body} satisfies
\begin{equation}
                   \inn{v}{F}=4d^2r^2.       \label{eq:constanttest}
\end{equation}

\begin{plate}
\begin{tikzpicture}
\foreach \y/\lab in {2.12/{start or intermediate},1.29/{terminal},.46/{successful output}}{
  \node[note,anchor=east] at (4,\y) {\lab};}
\fill[Ember!18] (4.28,1.88) rectangle (12.28,2.36);
\draw[Ember,thick] (4.28,1.88) rectangle (12.28,2.36);
\node at (8.28,2.12) {$4d\langle v,G\rangle$};
\fill[Ocean!14] (4.28,1.05) rectangle (12.28,1.53);
\draw[Ocean,thick] (4.28,1.05) rectangle (12.28,1.53);
\node at (8.28,1.29) {$\langle v,W_t\rangle$};
\draw[mass] (4.28,.22) rectangle (8.28,.70);
\node[note] at (6.28,.46) {at most $1/2$};
\draw[Ocean,fill=Ocean!14,thick] (8.28,.22) rectangle (9.78,.70);
\node[note] at (9.03,.46) {$3/16$};
\draw[Slate,densely dashed] (8.28,.04)--(8.28,2.57);
\draw[Slate,pattern=north east lines,pattern color=Slate!40] (9.78,.22) rectangle (12.28,.70);
\node[note,fill=white,inner sep=1pt] at (11.03,.46) {possible loss};
\node[above,note] at (4.28,2.48) {$0$};
\node[above,note] at (8.28,2.48) {$1/2$};
\node[above,note] at (12.28,2.48) {$1$};
\end{tikzpicture}
\captionof{figure}{Normalize the test value by $4d^2r^2$ and take $d=8$.
Moving within a ball can lose at most $5/16$. The cube caps the orange
contribution at $1/2$. Even in the least favourable split the last
block must supply at least $3/16$.}
\end{plate}

\begin{lemma}[Output list]\label{lem:output}
If $y\in C_x$ and $\|y\|_\infty\le2A$, then $x_t\in B_{y,t}$.
\end{lemma}
\begin{proof}
Every point of $C_x$ is within $r$ of a convex combination of centres.
To see this, replace each point in the combination by the centre of its ball.
The weighted displacement has norm at most the largest radius.
We have $\|G\|_2\le nr$ and $\|F\|_2\le(d^2+2d)r$ since $d=4n$.
Equation~\eqref{eq:constanttest} gives
\[
       \inn{y}{F}\ge(3d^2-2d)r^2 .
\]
The $ns$ entries of $G$ are $A$, so the cube gives
$4d\inn{y}{G}\le 8dnr^2=2d^2r^2$.
Consequently $\inn{y}{W_t}\ge(d^2-2d)r^2$.

If $x_t$ were absent, apply~\eqref{eq:nonhit} to both signs with $a=0$.
Using $\|y\|_2\le(4nd+1)r$ would give
\[
 \inn{y}{W_t}\le 2c\|y\|_2
       \le (16+n^{-2})r^2\le 17r^2.
\]
But $n\ge2$ and $d\ge8$, so $d^2-2d\ge48$.
\end{proof}
The functional used to \emph{prove} the implication can depend on the
word. The resulting list uses only $y$ and the last dictionary.

\clearpage
\section{How many letters fit in the available dimension?}\label{sec:size}
Each row needs $g$ cells per slot, each cell $w+1$ coordinates.
The start uses $s$ further coordinates. We can therefore fit the
construction if $s+ns g(w+1)\le p$. Unused coordinates carry zero
in all centres. The balls still have the full ambient dimension.

\begin{lemma}[Choice of letters]\label{lem:code}
For $s,g\ge1$ and $D\ge2$ put $h=\lfloor s/D\rfloor+1$.
There are $L$ strings of length $s$ on $g$ symbols such that two
different strings agree in fewer than $h$ rows and
$\log L\ge h\log(g/(3D))$.
\end{lemma}
\begin{proof}
Choose a maximal family with the stated agreement property.
Every string must agree with some chosen string on at least $h$ rows,
or we could add it. For one chosen string, specifying those $h$ rows
leaves $s-h$ symbols free. Hence
\[
        g^s\le L\binom{s}{h}g^{s-h},
        \qquad \binom{s}{h}\le(es/h)^h\le(3D)^h .
\]
This is the greedy packing argument for codes~\cite{gilbert}.
\end{proof}

\begin{plate}
\begin{tikzpicture}
\foreach \j/\a/\b in {0/2/1,1/3/3,2/0/2,3/1/1,4/1/0,5/2/0,6/0/1}{
 \pgfmathsetmacro{\x}{.65+.94*\j}
 \node[tag] at (\x,2.92) {\the\numexpr\j+1\relax};
 \ifnum\a=\b
   \fill[Pine!13] ({\x-.4},.28) rectangle ++(.8,2.38);
   \draw[Pine,thick] ({\x-.4},.28) rectangle ++(.8,2.38);
 \fi
 \foreach \v in {0,1,2,3}{
  \draw[guide] ({\x-.33},{.63+.55*\v})--++(.66,0);
 }
 \node[dot] at ({\x-.12},{.63+.55*\a}) {};
 \node[square] at ({\x+.12},{.63+.55*\b}) {};
}
\node[note] at (3.46,-.03) {row number};
\node[dot] at (8,2.47) {};
\node[note,anchor=west] at (8.27,2.47) {word already chosen};
\node[square] at (8,1.93) {};
\node[note,anchor=west] at (8.27,1.93) {candidate word};
\draw[Pine,thick,fill=Pine!13] (7.87,1.23) rectangle ++(.26,.26);
\node[note,anchor=west] at (8.27,1.36) {same symbol in both words};
\node[note,anchor=west,align=left] at (7.81,.51)
  {If $h=2$, these two words\\cannot both be chosen.};
\end{tikzpicture}
\captionof{figure}{A small illustration of the counting argument.
For an excluded word one may mark any $h$ coincidences. Counting all
possible marks overestimates the number of excluded words, which gives
the required lower bound on the chosen family.}
\end{plate}

\subsection{Keeping both the distance and dimension budgets}
Set $Z=[(4n+1)d]^2$, $Y=1+n(w+1)$ and $F_0=Z+108Y^2D^2$.
The first term limits the distance to the witness.
The second makes the cell alphabet large enough for the packing
estimate to retain a fixed fraction of $\log(2+p/K)$.
For $K\ge Z$ and $p\ge F_0$ choose
\[
     s=\max\{1,\lfloor K/F_0\rfloor\},
       \qquad g=\left\lfloor\frac p{sY}\right\rfloor .
\]
If $s=1$, then $Zs\le K$ and $F_0s\le p$ by the two hypotheses.
For $s>1$ both follow from $F_0s\le K\le p$.
In all cases $K\le 2F_0s$ and $g\ge1$.
Since $s+ns g(w+1)\le sgY\le p$, all the required coordinates fit.

\clearpage
\subsection{Putting the two counts together}
Write $X=p/K\ge1$. The floor in $g$ loses at most a factor of two.
Since $s\le K$ and $F_0s\le p$,
\[
       F_0\le p/s\le 2gY,\qquad X\le 2gY .
\]
The point of the extra factor in $F_0$ is now visible.
Multiplying the last upper bounds gives
$108Y^2D^2 X\le 4g^2Y^2$. Thus
\[
     g^2\ge 27D^2X\ge (3D)^2(2+X).
\]
Lemma~\ref{lem:code} with $h\ge s/D$ supplies an alphabet satisfying
\begin{equation}
     \log L\ge\frac{s}{2D}\log(2+p/K)
        \ge \frac{H(p,K)}{4F_0 D}.
     \label{eq:alphabet}
\end{equation}

\begin{plate}
\begin{tikzpicture}
\node[tag] at (2.6,2.33) {GEOMETRY REQUIRES};
\node[tag] at (11.54,2.33) {PROTOCOL ALLOWS};
\draw[Ocean,thick] (0,1.96)--(5.26,1.96);
\draw[Ember,thick] (8.68,1.96)--(14.46,1.96);
\node at (2.6,1.38) {$\displaystyle\frac{H(p,K)}{4F_0 D}$};
\node[font=\large] at (6.94,1.38) {$\le\ \log L\ \le$};
\node at (11.54,1.38) {$\log\!\big(3DM[1+tq(t+1)]\big)$};
\draw[Ocean,->] (2.6,.87)--(2.6,.46);
\draw[Ember,->] (11.54,.87)--(11.54,.46);
\node[note] at (2.6,.14) {rows $\times$ information per row};
\node[note] at (11.54,.14) {messages $\times$ opportunities to hit a list};
\end{tikzpicture}
\captionof{figure}{The size of one letter alphabet links the two arguments.
The word has $t+1$ letters, but one successful transcript must still
account for a letter its simulated version did not use.}
\end{plate}

\begin{proof}[Proof of necessity in Theorem~\ref{thm:access}]
For $p\ge F_0$, use the bodies~\eqref{eq:body} with the alphabet just
constructed. They satisfy the promise because $Zs\le K$.
Lemmas~\ref{lem:identical} and~\ref{lem:output} verify the two list
properties. Lemma~\ref{lem:count} with $\ell=2D$ gives
$L\le3DM[1+tq(t+1)]$.
Combine this with~\eqref{eq:alphabet} and use
$1+tq(t+1)\le q[1+t(t+1)]$. We obtain~\eqref{eq:lower} with
\begin{equation}
    C_t=4F_0D\,\big\{1+\log(3D[1+t(t+1)])\big\}.
    \label{eq:cost}
\end{equation}
Indeed $1+a+b\le(1+a)(1+b)$ for nonnegative $a,b$.
For $p<F_0$, $\log u\le u-1$ gives
$H(p,K)\le K+p\le2p<C_t$, which proves the same claim.
\end{proof}

The constants are deliberately loose. The conclusion concerns order
as $K$ grows with $t$ fixed. Giving the decoder a complete description
of $C$ changes the problem entirely. It could then repeat the encoder's
search without receiving any message. In the next application the
description is public and the benefit is a short computation at the
decoder after the message has been read.

\clearpage
\section{A matrix has many sets of coefficients}\label{sec:frame}
Suppose a receiver knows how to turn a list of coefficients into
a signal. We want to keep the largest coefficient small, for example
to fit a limited range of stored values. Extra coefficients give
freedom to move without changing the signal. How much of that
freedom should the receiver have to search through?

Take $D=(4/5,3/5)$ and ask for $Dx=1$. The minimum Euclidean norm
solution is $u=(4/5,3/5)^{\mathsf T}$. We may move along
$v=(-3/5,4/5)^{\mathsf T}$ at no cost in synthesis. The largest entry
drops from $4/5$ to $5/7$ at $x=u+v/7$. This is optimal, since
$1\le(7/5)\|x\|_\infty$. A budget $B=1/7$ on the motion suffices.

\begin{plate}
\begin{tikzpicture}
\begin{scope}[x=5.55cm,y=5.55cm]
 \draw[axis] (-.018,0)--(1.13,0) node[right] {$x_1$};
 \draw[axis] (0,-.018)--(0,1.065) node[above] {$x_2$};
 \draw[Pine!65,fill=Pine!5,dashed] (0,0) rectangle (.714286,.714286);
 \draw[Ocean,line width=1pt] (.50,1)--(1.06,.25333);
 \draw[guide,dashed] (0,0)--(1.06,.795);
 \draw[Ember,line width=1.6pt] (.885714,.485714)--(.714286,.714286);
 \draw[Ocean,->] (0,0)--(.8,.6);
 \draw[Pine,->] (0,0)--(.714286,.714286);
 \node[dot] at (.8,.6) {};
 \node[target] at (.714286,.714286) {};
 \node[note,anchor=west] at (.84,.635) {$u$};
 \node[note,anchor=south west] at (.732,.744) {$u+v/7$};
 \node[note,Ocean] at (.318,.937) {$Dx=1$};
 \node[note,anchor=north] at (.714,0) {$5/7$};
 \node[note,anchor=east] at (0,.714) {$5/7$};
\end{scope}
\begin{scope}[shift={(8.36,.78)},x=1cm,y=1cm]
 \node[tag,anchor=west] at (0,4.38) {LARGEST COORDINATE};
 \draw[axis] (-.08,.39)--(5.76,.39) node[right] {$s$};
 \draw[axis] (.15,.21)--(.15,3.96);
 \draw[guide,dashed] (3.15,.39)--(3.15,2.32);
 \draw[Ocean,thick] (.15,3.52)--(4.65,1.72);
 \draw[Ember,thick] (.15,.72)--(4.65,3.12);
 \draw[Ocean,line width=1.65pt] (.15,3.52)--(3.15,2.32);
 \draw[Ember,line width=1.65pt] (3.15,2.32)--(4.65,3.12);
 \node[note,Ocean,anchor=west] at (.56,3.76) {$4/5-3s/5$};
 \node[note,Ember,anchor=west] at (3.28,3.46) {$3/5+4s/5$};
 \node[target] at (3.15,2.32) {};
 \node[note,anchor=east] at (0,3.52) {$4/5$};
 \draw[guide,dashed] (.16,2.32)--(3.15,2.32);
 \node[note,anchor=east] at (0,2.32) {$5/7$};
 \node[note,below] at (3.15,.39) {$1/7$};
 \node[note,below] at (4.65,.39) {$3/14$};
 \node[note,anchor=north] at (2.53,-.47) {motion $x=u+sv$};
 \node[note,anchor=east] at (0,.72) {$3/5$};
 \node[note,below] at (.15,.39) {$0$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Left, the first square touching the synthesis line
has a corner at the optimum. The orange segment shows the allowed
motion for $|s|\le1/7$. Right, the larger of the two entries changes
identity precisely at that corner. The vertical scale is enlarged.}
\label{fig:line}
\end{plate}

Now let $d,N,m\ge1$ and fix a real $d\times N$ Parseval frame $D$,
meaning $DD^{\mathsf T}=I_d$. Write $U=D^{\mathsf T}$ and $Q=I_N-UD$.
The columns of $U$ are orthonormal and $Q$ projects onto $\ker D$.
For a target $W\in\R^{d\times m}$ every exact representation is
\[
         X=UW+QX,\qquad DX=W,\qquad X\in\R^{N\times m}.
\]
We use $\op{X}=\sup_{\|v\|_2=1}\|Xv\|_2$,
$\|X\|_F^2=\sum_{ij}X_{ij}^2$ and $\mx{X}=\max_{ij}|X_{ij}|$.
Define the best attainable entry size at budget $B\ge0$ by
\begin{equation}
 F_D(W,B)=\min\{\mx{Z}:DZ=W,\ \op{QZ}\le B\}.
 \label{eq:opt}
\end{equation}
The feasible set is a translate of a compact ball in the kernel
and contains $UW$. The minimum exists. For every input vector $v$,
$\|Xv\|_2^2=\|Wv\|_2^2+\|QXv\|_2^2$.
Thus the budget bounds added energy in every direction simultaneously.
It need not bound $\op{X}$ by $B$.

\clearpage
\subsection{Two finite codes for one matrix}\label{sec:codes}
The frame and parameters are shared in advance. One message is sent
for the entire matrix. Write $p=dm$ for the number of input entries and
$P=Nm$ for the number of coefficients. The input satisfies $\op{W}\le1$.
A decoder is a fixed map from a finite alphabet to matrices. The ones
below use exact real arithmetic and at most one operation which caps
all singular values of a matrix at a specified level.
The output entries are integer multiples of an agreed step, which can
depend on the message.

\begin{theorem}[Comparison on the original input]\label{thm:matrix}
Let $0<\epsilon\le1/2$, $B>0$ and $0<\mu\le\min(1,B)$.
For every $D$ there are two deterministic decoders. For each input
one can choose a message giving
\begin{equation}
            \op{DX-W}\le\epsilon,\qquad \op{DX}\le1 .
            \label{eq:synth}
\end{equation}
The available guarantees on that same output are as follows.

\smallskip
\entry{Explicit grids.}
For any $0\le\eta\le1$, at most
$(8192/(\mu\epsilon))^p\,2^{27P}$ messages suffice for
\begin{equation}
 \op{QX}\le B+\eta,\qquad
 \mx{X}\le5F_D\big(W,B+(\eta+\mu\epsilon)/8\big).
 \label{eq:explicit}
\end{equation}
The decoder reconstructs its input to the clipping operation directly
from integer fields.

\smallskip
\entry{A shared table of centres.}
At most $(65536/(\mu\epsilon))^p\,2^{140P}$ messages suffice for
\begin{equation}
          \op{QX}\le(1-\epsilon)B,\qquad \mx{X}\le5F_D(W,B).
          \label{eq:edge}
\end{equation}
This construction allows a finite table of grid points fixed before
$W$ is known. The table can be exponentially large.
\end{theorem}

For fixed $\mu$ the two bounds give
$p\log_2(1/\epsilon)+O(P)$ bits, by indexing the alphabet and rounding
the length up. The constants are for proofs of order.
The comparison with $F_D$ is per input, even when the optimal entries
are arbitrarily small. Neither code needs the value of $F_D$.

\leanlabel{Conclusion of Advice.pointwise\_boundary\_codec}
{\fvset{fontsize=\footnotesize}
\begin{Verbatim}
      ∀ W : Mat δ κ, OpLE 1 W → ∃ l ∈ L,
      let X := pointRead U B μ ε l
      OpLE ε (synth U X-W) ∧ OpLE 1 (synth U X) ∧ OpLE ((1-ε)*B) (Q U X) ∧
      ∀ Z ∈ frameSet U W B, ∀ T : ℝ, Box T Z → Box (5*T) X := by
\end{Verbatim}
}
The order of the quantifiers matters. The same message works against
every exact competitor $Z$ for $W$. Its length includes the instructions
for the final rounding. No singular vectors or other input-dependent
real numbers are passed separately.

\begin{proposition}[Precision cost]\label{prop:volume}
Any fixed decoder covering every input with synthesis error at most
$\epsilon>0$ needs at least $\epsilon^{-p}$ messages.
\end{proposition}
\begin{proof}
Its reconstructions $DX$ are centres of radius-$\epsilon$ translates of
the operator unit ball. That ball has positive finite $p$-dimensional
volume. Each translate covers at most $\epsilon^p$ times this volume.
\end{proof}

\clearpage
\subsection{What the decoder actually projects}\label{sec:clip}
Fix a centre $C\in\R^{d\times m}$ and a kernel allowance $b\ge0$.
Our feasible set is
\[
   \mathcal F(C,b)=\{X:DX=C,\ \op{QX}\le b\}.
\]
The projection for our search uses Frobenius distance. The constraint
uses operator norm. These choices make one projection particularly
simple. Let $\clip_b$ replace each singular value $\sigma$ by
$\min(\sigma,b)$ and keep both singular bases.

\begin{lemma}[Projection formula]\label{lem:frameproj}
For any query matrix $V$,
\[
      \proj_{\mathcal F(C,b)}(V)=UC+\clip_b(QV).
\]
\end{lemma}

\begin{plate}
\begin{tikzpicture}
\begin{scope}
\node[tag] at (2.71,3.49) {SPLIT THE QUERY};
\draw[axis] (0,.38)--(5.76,.38) node[below] {$\operatorname{im} U$};
\draw[axis] (.29,.1)--(.29,3.14) node[right] {$\ker D$};
\draw[Ocean,dashed] (.29,2.78)--(4.94,2.78)--(4.94,.38);
\draw[Ocean,->,thick] (.29,.38)--(4.94,2.78) node[right] {$V$};
\draw[Ember,->,thick] (.29,.38)--(.29,2.78) node[midway,left] {$QV$};
\draw[Pine,->,thick] (.29,.38)--(2.19,.38) node[midway,below] {$UC$};
\draw[Pine,line width=1.8pt] (2.19,.38)--(2.19,2.06);
\node[target] at (2.19,2.06) {};
\draw[Slate,dashed] (4.94,2.78)--(2.19,2.06);
\node[note,anchor=south] at (2.04,2.14) {projection};
\end{scope}
\begin{scope}[shift={(8.06,0)}]
\node[tag] at (2.75,3.49) {CLIP THE SINGULAR VALUES OF $QV$};
\foreach \j/\u/\v in {0/2.5/1.45,1/1.91/1.45,2/.97/.97,3/.52/.52}{
 \pgfmathsetmacro{\x}{.51+1.39*\j}
 \fill[Ember!16] (\x,.32) rectangle ++(.36,\u);
 \draw[Ember] (\x,.32) rectangle ++(.36,\u);
 \fill[Pine] ({\x+.4},.32) rectangle ++(.36,\v);
 \node[note] at ({\x+.38},.04) {$\sigma_{\the\numexpr\j+1\relax}$};}
\draw[Slate,dashed] (.12,1.77)--(5.9,1.77) node[right] {$b$};
\draw[Slate] (.12,.32)--(5.9,.32);
\end{scope}
\end{tikzpicture}
\captionof{figure}{The component in the range of $U$ is prescribed.
Within the kernel, each orange singular value is replaced by the
green one. Multiplying the whole matrix by a common factor would also
shorten the directions already below the cap.}
\label{fig:clip}
\end{plate}

\begin{proof}
Write a candidate as $UC+Y$ with $DY=0$ and $\op{Y}\le b$.
The Pythagorean identity
\[
    \|V-UC-Y\|_F^2
         =\|DV-C\|_F^2+\|QV-Y\|_F^2
\]
leaves only the second term to minimize.
Work in singular bases of $QV$. Each diagonal entry of the transformed
$Y$ has absolute value at most $b$. Off-diagonal entries only add
squares to the objective. Clipping the diagonal achieves the resulting
coordinatewise minimum and respects the operator bound. Its nonzero
left singular directions still lie in $\ker D$, so the kernel constraint
also holds. This is the spectral proximal formula~\cite[Eq.~(6.10)]{prox}
with the column constraint checked explicitly.
\end{proof}

For the line in Figure~\ref{fig:line}, $QV$ has only one singular
value. Clipping it is simply stopping the motion along $v$ at the
nearer endpoint if the proposed step goes too far.
In higher dimensions the same calculation works for all the columns
together.

\leanlabel{The constraint and the projection in Advice.Frame}
{\fvset{fontsize=\footnotesize}
\begin{Verbatim}
def frameSet (W : Mat δ κ) (B : ℝ) : Set (Mat ι κ) :=
  {X | synth U X = W ∧ OpLE B (Q U X)}

theorem proj_frameSet (W : Mat δ κ) {B : ℝ} (hB : 0 ≤ B) (V : Mat ι κ) :
    proj (frameSet U W B) V = lift U W + spectralClip B (Q U V) := by
\end{Verbatim}
}
Here $\delta,\iota,\kappa$ index the $d$ signal coordinates, $N$
coefficients and $m$ columns, respectively. Lean forms an orthonormal
basis of eigenvectors of the Gram matrix and caps the lengths of their
images. Images for zero eigenvalues remain zero.

\clearpage
\subsection{Letting failures choose the amplitude}
The search in Lemma~\ref{lem:budget} takes a target amplitude as input.
The encoder does not know the right value for $\mathcal F(C,b)$.
A failed attempt is useful precisely because its cost has been capped.

\begin{lemma}[Choosing a scale]\label{lem:scale}
Let $a>0$ and suppose $2^P a\ge\mx{UC}$. There are a level $0\le j\le P$
and an integer $N\times m$ matrix $k$ of entrywise $\ell_1$ norm
at most $2P$ such that
\begin{equation}
  \begin{aligned}
    Y&=UC+\clip_b\big(Q(-2^{j-1}a k)\big)\in\mathcal F(C,b),\\
    \mx{Y}&\le4\max\{a,\mx{Z}\}\qquad (Z\in\mathcal F(C,b)).
  \end{aligned}
  \label{eq:read}
\end{equation}
The encoder uses at most $(P+1)(2P+1)$ projections. The decoder
evaluates~\eqref{eq:read} once. The number of possible $(j,k)$ is at
most $2^{5P}$.
\end{lemma}
\begin{proof}
At level $j$ take $A_j=2^j a$ and restart at the origin. Use the
half step $\Delta=A_j/2$ with the exact projector. Give the search
$2P$ corrections. A candidate with entries bounded by $A_j$ has squared
Frobenius norm at most $P A_j^2$. The proof of
Lemma~\ref{lem:budget} therefore forces success at this level whenever
such a candidate exists. In particular the search stops by level $P$
because $UC$ itself is feasible.

Use the first success. If $j=0$, the output bound is $2a$.
If $j>0$, failure at $j-1$ implies $\mx{Z}>A_{j-1}$ for every feasible
$Z$, while $\mx{Y}\le2A_j=4A_{j-1}$. Lemma~\ref{lem:frameproj} gives the
readout formula. Finally, the number of pairs is at most
$(P+1)\binom{4P}{2P}\le2^{5P}$ by~\eqref{eq:grid}.
\end{proof}

\begin{plate}
\begin{tikzpicture}
\foreach \i/\a/\b in {0/a/{2a},1/{2a}/{4a},2/{4a}/{8a},3/{8a}/{16a}}{
  \pgfmathsetmacro{\x}{.9+3.52*\i}
  \node[tag] at ({\x+.96},2.46) {level \i};
  \draw[Slate!45] (\x,.94) rectangle ++(1.92,1.09);
  \node[note] at ({\x+.96},1.67) {target $\a$};
  \node[note] at ({\x+.96},1.26) {accept $\le\b$};
  \ifnum\i<2
   \node[Ember] at ({\x+.96},.54) {failed};
   \draw[Ember,->,thick] ({\x+2.02},1.46)--++(1.4,0);
  \fi
  \ifnum\i=2
    \node[target] at ({\x+.28},.54) {};
    \node[Pine] at ({\x+1.21},.54) {send $j,k$};
  \fi
  \ifnum\i=3
    \draw[Slate] (\x,.94)--++(1.92,1.09);
    \node[Slate] at ({\x+.96},.54) {unused};
  \fi}
\end{tikzpicture}
\captionof{figure}{If level $1$ fails, no feasible matrix fits in $2a$.
The first success at level $2$ returns entries at most $8a$, which is
already within a factor of four. Success by itself gives no lower bound.}
\label{fig:levels}
\end{plate}

We have reduced the search information to $5P$ bits.
Two difficulties remain. The receiver needs a discrete description
of $C$, and rounding the final $Y$ must preserve the operator constraints.
Rounding every entry to its nearest neighbour can be disastrous if
many errors have the same sign.

\clearpage
\section{Rounding entries while controlling all directions}\label{sec:round}
Suppose all sixteen entries of a $4\times4$ matrix equal $1/2$.
Rounding them all up gives an error of operator norm $2$.
Keep the same entrywise error magnitudes, but choose the signs as in
the second panel. The error now has orthogonal rows of norm one, so
its operator norm is one.

\begin{plate}
\begin{tikzpicture}
\foreach \panel/\lab in {0/{all up},1/{balanced choices}}{
 \begin{scope}[shift={({5.45*\panel},0)}]
 \node[tag] at (1.48,3.04) {\lab};
 \foreach \r in {0,...,3}{
  \foreach \j in {0,...,3}{
   \pgfmathtruncatemacro{\parity}{mod(mod(\r,2)*mod(\j,2)+int(\r/2)*int(\j/2),2)*\panel}
   \pgfmathsetmacro{\x}{.39+.72*\j}
   \pgfmathsetmacro{\y}{2.49-.68*\r}
   \ifnum\parity=0
    \node[draw=Ocean,fill=Ocean!10,minimum width=.63cm,minimum height=.59cm,text=Ocean] at (\x,\y) {$+$};
   \else
    \node[draw=Ember,fill=Ember!9,minimum width=.63cm,minimum height=.59cm,text=Ember] at (\x,\y) {$-$};
   \fi}}
 \node[note] at (1.48,-.20) {error norm \ifnum\panel=0 $2$\else $1$\fi};
 \end{scope}}
\draw[flow] (3.25,1.44)--(5.1,1.44) node[midway,above,note] {change\\six signs};
\begin{scope}[shift={(9.26,.27)}]
\node[tag] at (2.2,2.77) {ONE GRID CELL};
\draw[axis] (.24,1.57)--(4.32,1.57);
\draw[Ocean,thick] (.56,1.41)--(.56,1.73);
\draw[Ocean,thick] (3.81,1.41)--(3.81,1.73);
\node[target] at (1.7,1.57) {};
\draw[<-,Pine] (.56,1.96)--(1.7,1.96) node[midway,above,note] {$1-f$};
\draw[->,Pine] (1.7,1.96)--(3.81,1.96) node[midway,above,note] {$f$};
\node[note] at (.56,1.08) {$jh$};
\node[note] at (3.81,1.08) {$(j+1)h$};
\node[note] at (2.1,.30) {input $(j+f)h$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{Each sign represents a rounding error of magnitude $1/2$.
In general the two possible errors have different magnitudes.
The arrows on the right give probabilities that make the mean error zero.}
\label{fig:round}
\end{plate}

\begin{lemma}[Two choices per entry]\label{lem:round}
For any real $k\times m$ matrix $Y$ and any $h>0$, choose each entry of
$X$ from $h\lfloor Y_{ij}/h\rfloor$ and the next grid point.
There is a choice such that
\begin{equation}
       \mx{X-Y}\le h,\qquad
       \op{X-Y}\le 8h\sqrt{\max(k,m)} .
       \label{eq:round}
\end{equation}
\end{lemma}

\begin{proof}
This is the usual independent-entry argument for the operator norm
of a random matrix~\cite[Theorem~4.4.3]{hdp}. We give it with the
constants needed here. Choose the upper point with probability equal to
the fractional part, independently in each entry. The entries of
$E=(X-Y)/h$ lie in $[-1,1]$ and have mean zero. The chord of the
exponential between $-1$ and $1$ gives, for each such entry $\xi$,
\[
   \mathbb E e^{s\xi}\le\mathbb E\!\left[
        \tfrac{1+\xi}{2}e^s+\tfrac{1-\xi}{2}e^{-s}\right]
        =\cosh s\le e^{s^2/2}.
\]
The last step follows by comparing power series.
For unit-ball vectors $u,v$ in dimensions $k,m$ respectively,
$\sum_{ij}u_i^2v_j^2\le1$. Multiply these inequalities at
$s=\lambda u_i v_j$ to obtain
$\mathbb E e^{\lambda u^{\mathsf T}Ev}\le e^{\lambda^2/2}$.
Markov's inequality with both signs at $\lambda=4\sqrt{M}$,
where $M=\max(k,m)$, gives
\[
          \Pr\{|u^{\mathsf T}Ev|>4\sqrt M\}\le2e^{-8M}.
\]

A Euclidean unit ball in dimension $l$ has a $1/4$-net inside the ball
of size at most $9^l$. Take a maximal $1/4$-separated set and compare
the disjoint open balls of radius $1/8$ with a ball of radius $9/8$.
Over the two nets the total failure probability is at most
$2\cdot9^{2M}e^{-8M}<1$. Choose a realization passing all the tests.
Replacing each unit vector by its net point changes the bilinear
form by at most $\op{E}/4+\op{E}/4$. Taking the supremum gives
$\op{E}\le4\sqrt M+\op{E}/2$, proving~\eqref{eq:round}.
\end{proof}

\clearpage
\section{How to compare with the input before rounding}\label{sec:feedback}
A direct plan would transmit a rounded version of $W$, then use
Lemma~\ref{lem:scale} on that version. This would compare our output
with the best coefficients for a different matrix. A small error in
operator norm can be concentrated in one entry and dominate the
optimal amplitude. We will round the \emph{lifted error} as well.

\subsection{A scale that also works for small inputs}
In the rest of the paper put $r=\min(N,m)$, $M=\max(N,m)$.
A rank bound on singular values gives
$\|V\|_F\le\sqrt r\,\op{V}$ for matrices with $N$ or $d$ rows and
$m$ columns. In particular $rM=P$. For each competitor $DZ=W$ with
$\mx{Z}\le T$ we have
\begin{equation}
      \|W\|_F\le\|Z\|_F\le\sqrt P\,T .
      \label{eq:rms}
\end{equation}
If $\|W\|_F\le\epsilon$, send a reserved zero message.
Otherwise define a scale index $i$ and precision $\delta$ by
\begin{equation}
  i=\left\lfloor\min\{\sqrt r,\|W\|_F/\epsilon\}\right\rfloor,
   \qquad
  \delta=\frac{\epsilon i}{\sqrt r}.
  \label{eq:precision}
\end{equation}
Then $1\le i\le P$, $0<\delta\le\epsilon$ and
$\delta\sqrt r\le\|W\|_F\le2i$.
For the last inequality, $\|W\|_F$ is at most both arguments of
the minimum, and flooring a number at least one loses at most a factor two.

For a matrix with $k$ rows define the step
\[
 h_k(\delta)=\frac{\mu\delta}{256\sqrt{\max(k,m)}} ,
       \qquad h=h_N(\delta).
\]
Lemma~\ref{lem:round} keeps the operator error at most $\mu\delta/32$.
Just as importantly, $h\le T/256$ by~\eqref{eq:rms}. The same step
works for every exact competitor, no matter how small the input is.

\begin{plate}
\begin{tikzpicture}
\begin{scope}[x=1.88cm,y=1.76cm]
 \draw[axis] (-.03,0)--(4.52,0) node[right] {$\|W\|_F$};
 \draw[axis] (0,-.05)--(0,1.57) node[above] {$\delta$};
 \draw[guide,dashed] (0,1.22)--(4.29,1.22);
 \draw[Ember,thick] (0,0)--(.5,0);
 \foreach \i in {1,2,3,4}{
  \pgfmathsetmacro{\x}{.5*\i}
  \pgfmathsetmacro{\y}{.305*\i}
  \draw[guide] (\x,0)--(\x,\y);
  \ifnum\i<4
   \draw[Ocean,very thick] (\x,\y)--++(.5,0);
   \draw[Ocean,fill=white] ({\x+.5},\y) circle[radius=1.8pt];
  \else
   \draw[Ocean,very thick] (\x,\y)--(4.16,\y);
  \fi
  \fill[Ocean] (\x,\y) circle[radius=1.8pt];}
 \fill[Ember] (.5,0) circle[radius=1.8pt];
 \draw[Ocean,fill=white] (.5,.305) circle[radius=1.8pt];
 \node[below,note] at (.5,0) {$\epsilon$};
 \node[below,note] at (2,0) {$4\epsilon$};
 \node[left,note] at (0,1.22) {$\epsilon$};
 \node[below,note] at (4,0) {$4$};
\end{scope}
\node[note,anchor=west,align=left] at (10.56,1.84) {Example with $r=16$\\and $\epsilon=1/2$};
\node[Ember,note,anchor=west] at (10.56,1.11) {zero message};
\draw[Ember,thick] (10.13,1.11)--(10.54,1.11);
\node[note,anchor=west] at (10.56,.58) {positive scale};
\draw[Ocean,very thick] (10.13,.58)--(10.54,.58);
\end{tikzpicture}
\captionof{figure}{The step increases only when the Frobenius norm
can support it. The initial zero interval is handled separately.
From $4\epsilon$ onward in this example, the precision stays at $\epsilon$.}
\label{fig:stairs}
\end{plate}

The index $i$ serves two purposes. It protects the relative comparison,
and later it will bound the total size of the integer fields.

\clearpage
\subsection{Transmit the part of the error that could make a peak}
Let $\rho=1-\epsilon/2$. We shrink the input to leave room both
for rounding and for the constraint $\op{DX}\le1$.
In what follows, ``round'' means choose any of the roundings
guaranteed by Lemma~\ref{lem:round}. A fixed order on the finitely many
choices suffices if a deterministic encoder is desired.

\begin{enumerate}
\item Round $\rho W$ at step $h_d(\delta)$ to $W_0$.
Write $\Delta=W_0-\rho W$, so $\op{\Delta}\le\mu\delta/32$.
\item Round $U\Delta$ at step $h$ to $G$. Its residual $E=G-U\Delta$
satisfies $\op{E}\le\mu\delta/32$ and $\mx{E}\le h$.
\item Send the integer fields defining $W_0$ and $G$. Both sides form
\begin{equation}
                 C=W_0-DG=\rho W-DE .
                 \label{eq:centre}
\end{equation}
\end{enumerate}

\begin{plate}
\begin{tikzpicture}
\node[word,minimum width=1.65cm,minimum height=.77cm] (w) at (1.04,2.75) {$\rho W$};
\node[word,minimum width=1.65cm,minimum height=.77cm] (z) at (5.30,2.75) {$W_0$};
\node[word,minimum width=1.65cm,minimum height=.77cm] (e) at (5.30,.61) {$U\Delta$};
\node[word,minimum width=1.65cm,minimum height=.77cm] (g) at (9.49,.61) {$G$};
\node[draw=Pine,fill=Pine!8,minimum height=.77cm,minimum width=2.64cm] (c) at (12.83,2.75) {$C=W_0-DG$};
\draw[link] (w)--(z) node[midway,above,note] {round};
\draw[link] (z)--(c) node[midway,above,note] {first field};
\draw[Ember,->,thick] (z)--(e) node[midway,right,note] {lift the error};
\draw[Ember,->,thick] (w.south) |- (e.west);
\draw[link] (e)--(g) node[midway,above,note] {round};
\draw[flow] (g.east) -| (c.south);
\node[note] at (11.71,.30) {second field};
\end{tikzpicture}
\captionof{figure}{The receiver gets $W_0$ and $G$. Their combination
cancels the first rounding error exactly. The remaining error is the
synthesis of a matrix $E$ which is small entry by entry.}
\label{fig:compensate}
\end{plate}

\begin{lemma}[Transfer of an exact competitor]\label{lem:transfer}
Put $v=(\eta+\mu\epsilon)/8$ and $b=B+\eta/2-\mu\epsilon/16$.
For every $Z\in\mathcal F(W,B+v)$ with $\mx Z\le T$ we have
\[
         \rho Z-E\in\mathcal F(C,b),\qquad
         \mx{\rho Z-E}\le \rho T+h .
\]
\end{lemma}
\begin{proof}
Equation~\eqref{eq:centre} gives the required synthesis.
For the kernel bound we use $\mu\le B$ and the slack built into $b$.
Indeed,
\[
 b-(1-\epsilon/4)(B+v)
   =3\eta/8+\epsilon B/4-3\mu\epsilon/16+\epsilon v/4\ge0 .
\]
Since $1-\epsilon/4=\rho+\epsilon/4$, this leaves at least
$\mu\epsilon/4$ above $\rho(B+v)$. The norm of $QE$ is at most
$\mu\delta/32$. The entrywise bound follows by addition.
\end{proof}

Only the proof uses $Z$. The receiver does not have to identify
the optimum for the input or the optimum for the transmitted centre.
A bound on $\op{\Delta}$ alone would leave the term $U\Delta$
in the transferred competitor. Its largest entry could be much larger
than $h$.

\clearpage
\subsection{Reconstructing the coefficients}\label{sec:read}
Both parties can compute the next starting scale from $C$ itself.
For a nonzero message use
\begin{equation}
           a=\frac{\|C\|_F}{2\sqrt P}.
           \label{eq:scale}
\end{equation}
In fact $\|DE\|_F\le\sqrt r\,\mu\delta/32\le\|W\|_F/32$.
Since $\rho\ge3/4$, we have $0<\|C\|_F\le2\|W\|_F$.
Thus $a\le T$ by~\eqref{eq:rms}.
Also $2^P\ge2\sqrt P$ for integers $P\ge1$, so
$2^P a\ge\|C\|_F=\|UC\|_F\ge\mx{UC}$.

Apply Lemma~\ref{lem:scale} at this $a$ and the allowance $b$ from
Lemma~\ref{lem:transfer}. Round its result $Y$ once more with step $h$.
For each entry send just the bit specifying which of the two neighbours
to use. The readout is consequently
\begin{equation}
 \begin{aligned}
   Y&=UC+\clip_b\big(Q(-2^{j-1}ak)\big),\\
   X_{uv}&=h\left(\left\lfloor Y_{uv}/h\right\rfloor+\tau_{uv}\right),
      \qquad \tau_{uv}\in\{0,1\}.
 \end{aligned} \label{eq:matrixread}
\end{equation}

\begin{proof}[Proof of the error bounds in~\eqref{eq:explicit}]
Put $J=X-Y$. Both $J$ and $E$ have operator norm at most
$\mu\delta/32$ and largest entry at most $h$.
Because $DY=C=\rho W-DE$, the synthesis is $\rho W+D(J-E)$.
Therefore
\[
 \begin{aligned}
  \op{DX-W}&\le\epsilon/2+\mu\delta/16\le\epsilon,\\
  \op{DX}&\le1-\epsilon/2+\mu\delta/16\le1,\\
  \op{QX}&\le b+\mu\delta/32\le B+\eta .
 \end{aligned}
\]
The competitor from Lemma~\ref{lem:transfer} and the choice $a\le T$
give the entry bound
\[
       \mx X\le4\max\{a,\rho T+h\}+h\le4T+5h\le5T.
\]
These inequalities hold simultaneously for every allowed $Z$.
Taking a minimizing $Z$ proves the comparison.
\end{proof}

\leanlabel{The full map in Advice.RelativeCodec}
{\fvset{fontsize=\footnotesize}
\begin{Verbatim}
def relativeRead (L μ ε η : ℝ) (l : ℕ × Letter δ ι κ) : Mat ι κ :=
  if l.1 = 0 then 0 else
  let d := Relative.prec ι κ ε l.1
  let V := Feedback.center U (Fields.data δ κ μ d l.2.a) (Fields.data ι κ μ d l.2.b)
  Fields.output (Relative.reconstruction U V (budget L μ ε η) l.2.j l.2.k) μ d l.2.t
\end{Verbatim}
}
Here \lean{L} is $B$, \lean{d} is $\delta$, and \lean{V} is $C$.
The fields \lean{a} and \lean{b} store the two integer arrays.
The letter also specifies $j,k$ and the output bits $\tau$.
The search history is absent from this function.

\clearpage
\subsection{Paying for all fields}\label{sec:price}
Why does the second rounded matrix not double the leading bit cost?
The matrix being rounded there has the scale of the first rounding
error. Shrinking the step shrinks its range as well.

\begin{plate}
\begin{tikzpicture}
\foreach \x/\wid/\labelname/\fc in {0/2.15/{level $i$}/Slate,2.26/3.91/{$W_0$ indices}/Ocean,6.28/2.37/{$G$ indices}/Pine,8.76/3.07/{search $j,k$}/Slate,11.94/2.22/{$\tau$}/Pine}{
 \draw[draw=\fc,fill=\fc!9] (\x,1.08) rectangle ++(\wid,.91);
 \node[font=\sffamily\small,text=\fc] at ({\x+.5*\wid},1.54) {\labelname};}
\draw[decorate,decoration={brace,amplitude=5pt},Ocean] (2.26,2.13)--(6.17,2.13)
 node[midway,above=6pt,note] {precision term $p\log_2(1/\epsilon)$};
\draw[decorate,decoration={brace,mirror,amplitude=4pt},Pine] (6.28,.93)--(14.16,.93)
 node[midway,below=5pt,note] {$18P+5P+P$ bits suffice for these fields};
\node[note] at (1.07,.53) {$\le P$ bits};
\end{tikzpicture}
\captionof{figure}{The explicit message, with schematic field widths.
Only the first integer array carries a cost growing with
$\log(1/\epsilon)$ at fixed $\mu$. The final bit mask frees the decoder
from searching for a good rounding.}
\label{fig:price}
\end{plate}

\begin{proof}[Proof of the alphabet bound in~\eqref{eq:explicit}]
Write $W_0=h_d(\delta)A_0$ and $G=hA_1$ with integer arrays $A_0,A_1$.
Let $|A|_1$ denote the sum of absolute entries.
Since $\|W_0\|_F\le\|W\|_F+\sqrt r\,\mu\delta/32\le3i$,
Cauchy--Schwarz gives
\[
 |A_0|_1\le\frac{3i\sqrt p}{h_d(\delta)}
        \le\frac{768\sqrt{pMr}}{\mu\epsilon}
        \le\frac{768P}{\mu\epsilon}.
\]
Here $i/\delta=\sqrt r/\epsilon$ and $p\le P$.
For $A_1$, $\op{G}\le\mu\delta/16$ and hence
\[
              |A_1|_1\le
       \frac{\sqrt P\sqrt r\,\mu\delta}{16h}=16P .
\]
Thus~\eqref{eq:grid} gives at most $\binom{18P}{16P}\le2^{18P}$
arrays $A_1$. The scale $i$ has at most $P+1\le2^P$ choices,
including zero, the search costs $5P$ bits, and $\tau$ costs $P$.

For $A_0$ count signs and magnitudes separately. With
$l=\lfloor768P/(\mu\epsilon)\rfloor$ there are at most
\[
 2^p\binom{p+l}{p}
 \le \big[2e(1+l/p)\big]^p
 \le \left(\frac{8192}{\mu\epsilon}\right)^p(P/p)^p .
\]
The apparent loss from having $P$ coefficients costs at most $2P$
bits, since $(P/p)^p\le e^P\le2^{2P}$. Multiplying the counts gives
$(8192/(\mu\epsilon))^p2^{27P}$ as asserted. To keep a fixed length,
index the tuples of allowed integers in any fixed order, padding the
zero case by zeros. No input-dependent codebook is needed.
\end{proof}

The count concerns messages. It does not charge for storing the
frame shared by both parties or for expanding the output after reading.

\clearpage
\section{When the kernel budget shrinks with the error}\label{sec:edge}
Why single out $(1-\epsilon)B$? If we have exact coefficients, we can
simply multiply them by $1-\epsilon$. The new error is at most $\epsilon$.
Both amplitude and kernel allowance shrink by exactly that factor.
Allowing a different approximation for every input might appear to do
better. The next result rules this out for uniform amplitude guarantees.

\begin{theorem}[Continuous boundary law]\label{thm:law}
Fix $D$, $m$, $A,B\ge0$ and $0\le\epsilon<1$.
The following two statements are equivalent.
\begin{enumerate}
\item Every $W$ with $\op W\le1$ has $DZ=W$, $\mx Z\le A$ and
      $\op{QZ}\le B$ for some $Z$.
\item Every such $W$ has a representation $X$ with $\op{DX-W}\le\epsilon$,
      $\mx X\le(1-\epsilon)A$ and $\op{QX}\le(1-\epsilon)B$.
\end{enumerate}
The equivalence holds with or without imposing $\op{DX}\le1$
in the second statement.
\end{theorem}

\begin{plate}
\begin{tikzpicture}
\node[tag,anchor=west] at (0,2.26) {NORMALIZED RESIDUAL};
\foreach \i/\lab in {0/{W_0},1/{W_1},2/{W_2}}{
 \node[word] (w\i) at ({.65+4.41*\i},1.57) {$\lab$};}
\foreach \i/\k in {0/1,1/2}{
 \draw[link] (w\i)--(w\k) node[note,midway,fill=white] {subtract $DX_\i$\\divide by $\epsilon$};}
\draw[link] (w2)--++(2.91,0) node[right] {$\cdots$};
\foreach \x/\w/\lab/\col in {0/6.8/{1/2}/Ocean,6.8/3.4/{1/4}/Pine,10.2/1.7/{1/8}/Ocean,11.9/.85/{}/Pine,12.75/.425/{}/Ocean,13.175/.2125/{}/Pine}{
 \draw[\col,fill=\col!14] (\x,.04) rectangle ++(\w,.56);
 \node[note] at ({\x+.5*\w},.32) {$\lab$};}
\node at (13.72,.32) {$\cdots$};
\end{tikzpicture}
\captionof{figure}{For $\epsilon=1/2$ the successive corrections use at
most $1/2,1/4,1/8,\ldots$ of each exact budget. Dividing the remaining
error by $\epsilon$ restores an input in the unit ball.}
\label{fig:series}
\end{plate}

\begin{proof}
Scaling gives the forward implication with the extra synthesis bound.
For the reverse implication $\epsilon=0$ is immediate.
Otherwise set $W_0=W$, choose $X_j$ supplied by the second statement
for $W_j$, and set $W_{j+1}=(W_j-DX_j)/\epsilon$.
Each $W_j$ remains in the operator unit ball. The partial sum
$Z_k=\sum_{j<k}\epsilon^j X_j$ satisfies
\[
  DZ_k=W-\epsilon^k W_k,\quad
  \mx{Z_k}\le(1-\epsilon^k) A,\quad
  \op{QZ_k}\le(1-\epsilon^k)B .
\]
Take a limit point in the compact entrywise cube. The error tends to
zero, and both constraints are closed.
\end{proof}

Thus the optimal uniform amplitude is exactly
$(1-\epsilon)\sup_{\op W\le1} F_D(W,B)$.
This conclusion uses the guarantee on the \emph{whole} input ball
each time a residual is fed back. It gives no such equality for the
best approximation to a single fixed matrix.

\clearpage
\section{Spending the error in a useful direction}\label{sec:cover}
Scaling an exact solution by $1-\epsilon$ may use the entire
synthesis allowance. There is then no obvious room for rounding.
An isotropic grid fine enough to leave room of order
$\epsilon/\sqrt P$ could cost an extra $\tfrac12 p\log_2 P$ bits.
We will use most of the allowed error for a displacement
\emph{within a small cell} of the input ball.

\subsection{Cells small in two different ways}
In this section assume $\|W\|_F\ge1/2$. The other inputs will be
handled by the explicit code. We want another matrix $Y$ such that
\begin{equation}
  \op Y\le1,\quad
  \op{W-Y}\le\tfrac12,\quad
  \mx{U(W-Y)}\le\frac{\|W\|_F}{4\sqrt P}.
  \label{eq:neighbour}
\end{equation}
The first two bounds control synthesis. The last one makes a change
in the lifted coefficients affordable even for the best competitor.

\begin{lemma}[Local cells]\label{lem:cell}
There is a family of at most $2^{133P}$ compact convex sets of positive
volume in the input space such that every $W$ under consideration
belongs to some member $K$ for which \emph{every} $Y\in K$
satisfies~\eqref{eq:neighbour}.
\end{lemma}
\begin{proof}
Let $i=\lfloor2\|W\|_F\rfloor$. Then
$1\le i\le2P$ and $\|W\|_F\le i\le2\|W\|_F$.
Round $UW$ at step $g=i/(128\sqrt P)$ to $G$ by
Lemma~\ref{lem:round}. Since $\|W\|_F\le\sqrt r$, we have
$8g\sqrt M\le1/8$. Define
\[
 K=\{Y:\op Y\le1,\quad\op{UY-G}\le1/4,\quad\mx{UY-G}\le2g\}.
\]
The set is closed, bounded and convex. At $W$ the last two inequalities
hold with a factor of two to spare. Moving a sufficiently small
positive distance from $W$ toward zero makes all three strict, so
$K$ has positive volume. For any $Y\in K$, two triangle inequalities give
$\op{W-Y}\le1/2$ and
$\mx{U(W-Y)}\le4g\le\|W\|_F/(4\sqrt P)$.

The integer mass of $G/g$ is at most
\[
          \frac{\sqrt P\,\|UW\|_F}{g}+P
         =\frac{\sqrt P\,\|W\|_F}{g}+P\le129P .
\]
By~\eqref{eq:grid} there are at most $2^{131P}$ possible arrays.
Allowing $2P+1\le2^{2P}$ indices gives the stated family after
discarding cells of zero volume.
\end{proof}

\stephead{The remaining task.}
Choose a number $0<\alpha<\epsilon$. For each cell we would like a
short table of centres $C_0$ so that $W=C_0+\alpha Y$ for some $Y$
in the same cell. Then
$C_0=(1-\alpha)W+\alpha(W-Y)$ has operator norm at most
$1-\alpha/2$, and its departure from $(1-\alpha)W$ is small after
lifting. The cell can be very asymmetric. The next lemma handles
that issue without a loss depending on its shape.

\clearpage
\subsection{Covering by smaller copies of the same cell}
\begin{lemma}[Translated copies]\label{lem:cover}
Let $K\subset\R^p$ be compact, convex and of positive volume.
For $0<\alpha\le1$, at most $(6/\alpha)^p$ translates of $\alpha K$
cover $K$.
\end{lemma}

\begin{plate}
\begin{tikzpicture}
\begin{scope}[shift={(1.68,1.26)},x=1.39cm,y=1.03cm]
  \draw[Ocean,fill=Ocean!5,thick] (0,0)--(3,0)--(0,3)--cycle;
  \draw[Ember,dashed,thick] (-1,2)--(2,2)--(2,-1)--cycle;
  \draw[Pine,fill=Pine!20,thick] (0,1)--(0,2)--(1,2)--(2,1)--(2,0)--(1,0)--cycle;
  \node[target] at (1,1) {};
  \node[below left] at (1,1) {$q$};
  \node[Pine] at (.49,1.51) {$S$};
  \node[Ocean] at (.32,2.90) {$K$};
  \node[Ember] at (2.35,1.88) {$2q-K$};
\end{scope}
\begin{scope}[shift={(7.59,.76)}]
  \foreach \dx/\dy/\cl in {0/0/Ocean,1.55/.48/Ember}{
    \begin{scope}[shift={(\dx,\dy)},x=1.52cm,y=1.04cm]
     \draw[\cl,fill=\cl!10,fill opacity=.7,thick]
        (0,1)--(0,2)--(1,2)--(2,1)--(2,0)--(1,0)--cycle;
    \end{scope}}
  \fill[Ink] (2.31,1.20) circle[radius=2.1pt];
  \draw[Ink] (2.31,1.20)--(2.31,3.01);
  \node[note,above] at (2.31,3.01) {common point};
  \node[Ocean] at (.85,-.41) {$x+\tfrac{\alpha}{2} S$};
  \node[Ember] at (4.28,-.41) {$v_i+\tfrac{\alpha}{2} S$};
\end{scope}
\end{tikzpicture}
\captionof{figure}{A triangle and its reflection share a centrally
symmetric hexagon. On the right, any new translate must meet a packed
translate. Reflecting one witness to the intersection produces a point
of $K$ in the required decomposition of $x$.}
\label{fig:cover}
\end{plate}

\begin{proof}
We recall the symmetric-core estimate of Stein~\cite[Theorem~4]{stein},
also discussed by Dadush~\cite[§3.1]{dadush}.
For $a\in\R^p$, the set $K\cap(a-K)$ is symmetric about $a/2$.
Its volume integrated over all $a$ is
\[
 \int\!\int {\bf1}_K(y){\bf1}_K(a-y)\,dy\,da=\Vol(K)^2 .
\]
The integrand after the inner integration vanishes outside $K+K=2K$.
Hence some $q$ gives a set $S=K\cap(2q-K)$ with
$\Vol(S)\ge2^{-p}\Vol(K)$.

Take as many pairwise disjoint closed translates
$v_i+(\alpha/2)S$, $v_i\in K$, as possible. They lie inside
$(1+\alpha/2)K$ by convexity. Their number is bounded by
\[
 \frac{(1+\alpha/2)^p\Vol(K)}{(\alpha/2)^p\Vol(S)}
          \le (6/\alpha)^p ,
\]
so a family of maximum cardinality exists.
For any $x\in K$, maximality gives $u,v\in S$ and an $i$ with
$x+(\alpha/2)v=v_i+(\alpha/2)u$. Rearrange this as
\[
   x=(v_i-\alpha q)+\alpha\,\frac{u+(2q-v)}2 .
\]
The midpoint belongs to $K$ since $u,2q-v\in K$.
Thus the desired centres are $v_i-\alpha q$.
\end{proof}

The factor $6$ is inessential. The exponent $p=dm$ is decisive.
We pay for high precision in the dimension of the signal matrix,
even when its coefficient matrix is much larger.

\clearpage
\section{A finite table at the continuous boundary}\label{sec:table}
We now prove~\eqref{eq:edge}. For the larger inputs,
$\|W\|_F\ge1/2$, set
\[
   a=\frac1{2\sqrt P},\qquad
   \theta=\frac{\epsilon}{8\sqrt P},\qquad
   \alpha=\epsilon-\theta,\qquad \beta=1-\epsilon-\theta .
\]
Then $\epsilon/2\le\alpha<\epsilon$ and $\beta\ge0$.
The quantity $\theta$ leaves a margin for rounding both the centre
and the final coefficients.

\subsection{Make all shared centres discrete}
For each of the cells in Lemma~\ref{lem:cell} apply
Lemma~\ref{lem:cover} with $\alpha$. For every relevant $W$ some centre
$C_0$ has $W=C_0+\alpha Y$ with $Y$ satisfying~\eqref{eq:neighbour}.
Round each centre to a grid of step
$\theta/(256\sqrt{\max(d,m)})$ by Lemma~\ref{lem:round}.
The resulting table has size at most
\[
              2^{133P}(6/\alpha)^p\le 2^{133P}(12/\epsilon)^p .
\]
It depends on the frame and parameters and is fixed once for all inputs.
For an appropriate entry $C$ define $J=C-(W-\alpha Y)$.
We have
\begin{equation}
    \op J\le\theta/32,\qquad
    \op C\le 1-\alpha/2+\theta/32\le1 .
    \label{eq:ctable}
\end{equation}
The second estimate uses $C=(1-\alpha)W+\alpha(W-Y)+J$.

\begin{plate}
\begin{tikzpicture}
\node[tag,anchor=west] at (.2,2.6) {SYNTHESIS ERROR};
\draw[Slate] (.2,.76)--(14,.76);
\draw[Ocean,fill=Ocean!12] (.2,.91) rectangle (9.36,1.97);
\draw[Pine,fill=Pine!10] (9.36,.91) rectangle (13.84,1.97);
\node[note] at (4.77,1.44) {displacement $\alpha Y$ costs at most $\alpha$};
\node[note,align=center] at (11.6,1.44) {margin $\theta$\\two errors $\le\theta/32$ each};
\foreach \x/\lab in {.2/0,9.36/\alpha,13.84/\epsilon}{
 \draw[Slate] (\x,.61)--(\x,.81);
 \node[below] at (\x,.61) {$\lab$};}
\end{tikzpicture}
\captionof{figure}{Most of the error is spent along a matrix $Y$ close
to $W$ in the lifted coordinates. The rounding margin is enlarged here
for visibility. Transmitting a centre to this finer grid costs no extra
index bits because the list was fixed before rounding.}
\label{fig:margin}
\end{plate}

\subsection{Transfer a competitor without spending extra kernel norm}
Let $DZ=W$, $\op{QZ}\le B$ and $\mx Z\le T$.
By~\eqref{eq:rms}, $T\ge a$, and by~\eqref{eq:neighbour},
$\mx{U(W-Y)}\le T/4$.
For budget $\beta B$ at centre $C$, use the competitor
\[
       Z'=\beta Z+U(C-\beta W),\qquad
       C-\beta W=J+2\theta W+\alpha(W-Y).
\]
Its synthesis is $C$ and $QZ'=\beta QZ$ because $QU=0$.
For any matrix $L$, $\mx{UL}\le\op L$. Since $\theta\le\epsilon T/4$,
\[
 \mx{Z'}\le \beta T+\theta/32+2\theta+\alpha T/4
          \le\beta T+\epsilon T\le T .
\]
Thus the search on the transmitted centre still has a competitor
of amplitude at most $T$.

\clearpage
\subsection{Decode once and preserve both budgets}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:matrix}]
For $\|W\|_F\ge1/2$ use Lemma~\ref{lem:scale} with the selected centre
$C$, kernel budget $\beta B$ and start $a=1/(2\sqrt P)$.
It applies because $2^P a\ge1\ge\mx{UC}$.
By the preceding transfer, the returned matrix $V$ has $\mx V\le4T$.
Round it to $X$ at step $h_N(\theta)=\mu\theta/(256\sqrt M)$.
The resulting operator error is at most $\mu\theta/32$, and the step
is at most $T$. Consequently $\mx X\le5T$. Using~\eqref{eq:ctable}
and $DV=C$ gives
\[
 \begin{aligned}
 \op{DX-W}&\le\alpha+\theta/32+\mu\theta/32\le\epsilon,\\
 \op{DX}&\le1-\alpha/2+\theta/32+\mu\theta/32\le1,\\
 \op{QX}&\le\beta B+\mu\theta/32\le(1-\epsilon)B .
 \end{aligned}
\]
The centre index, the search pair and $P$ rounding bits give at most
$(12/\epsilon)^p2^{139P}$ messages in this branch.

For $\|W\|_F<1/2$, there is room to shrink further.
Put $\gamma=1-5\epsilon/4$ and use the explicit code on
$W'=\gamma W$ with parameters
\[
     B'=(1-\epsilon)B,\qquad \mu'=\mu/2,\qquad
     \epsilon'=\epsilon/4,\qquad \eta'=0 .
\]
They are admissible because $\epsilon\le1/2$.
Now $\op{W'-W}\le5\epsilon/8$, so the total error is at most
$7\epsilon/8$. The code gives $\op{DX}\le1$ and
$\op{QX}\le B'$. The competitor $\gamma Z$ is allowed since
$\gamma B\le B'$ and its amplitude is at most $T$.
This branch therefore also gives $\mx X\le5T$ and uses at most
$(65536/(\mu\epsilon))^p2^{27P}$ messages.

Use a disjoint union for the two alphabets. Their sum is bounded by
$(65536/(\mu\epsilon))^p2^{140P}$, including the branch selection.
This proves~\eqref{eq:edge} and completes the theorem.
\end{proof}

\begin{plate}
\begin{tikzpicture}
\node[word,minimum width=1.97cm] (w) at (1.14,1.41) {input $W$};
\node[word,minimum width=3.64cm] (s) at (7.26,2.13) {explicit grids on $\gamma W$};
\node[word,minimum width=3.64cm] (l) at (7.26,.59) {table index for $C$};
\node[draw=Pine,fill=Pine!7,minimum width=3.36cm,align=center] (v) at (12.39,1.41)
 {one clip at most\\and grid choices};
\draw[link] (w.east)--(s.west) node[pos=.51,above,note] {$\|W\|_F<1/2$};
\draw[link] (w.east)--(l.west) node[pos=.51,below,note] {$\|W\|_F\ge1/2$};
\draw[flow] (s.east)--(v.west);
\draw[flow] (l.east)--(v.west);
\end{tikzpicture}
\captionof{figure}{The small-input branch uses its extra synthesis
room to meet the tighter kernel budget. In the other branch, the table
contains only centres. The search displacement and the last rounding
bits are still sent with each message.}
\label{fig:routes}
\end{plate}

The table is an existence construction for a shared decoder.
Its size is a genuine cost if the decoder must be stored or set up.
The explicit-grid branch uses no such table of centres.

\clearpage
\section{What the two bounds measure}\label{sec:prior}
The lower bounds have different causes. In Theorem~\ref{thm:access}
even the feasible set is hidden. In Theorem~\ref{thm:matrix}
the frame is public and the encoder must convey an unknown input
to a specified accuracy. The volume bound applies however powerful
the decoder is.

\begin{center}
\small
\begin{tabular}{@{}p{.23\linewidth}p{.32\linewidth}p{.34\linewidth}@{}}
\toprule
 & \textbf{Projection search} & \textbf{Matrix coefficients}\\
\midrule
Public information & Start, radius, cube and query limits & Frame, dimensions and tolerances\\[3pt]
Unknown object & Convex set $C$ & Matrix $W$\\[3pt]
What a reply gives & A point of the true set & A projection computed from the received fields\\[3pt]
Reason bits are needed & A hidden last letter & Volume of the input ball\\
\bottomrule
\end{tabular}
\end{center}

\stephead{Sparse descriptions.}
The correction estimate is an instance of online mirror descent,
as shown after Lemma~\ref{lem:budget}. The sparse separation lemma of
Moran, Nachum, Panasoff and Yehudayoff~\cite[Lemma~1.6]{perceptron}
also obtains a short description from margin-driven updates.
It constructs a separating normal from differences of points of two
sets. Our integer vector instead specifies where to ask for an exact
projection. The converse must allow arbitrary processing of that answer.

\stephead{Parallel optimization.}
The dependence on the number of rounds is related to the lower bounds
of Diakonikolas and Guzm\'an~\cite{parallel} for local oracles
and Woodworth et al.~\cite[Theorem~2]{graph} for stochastic proximal
oracles on a dependency graph.
For an indicator function the proximal map is a projection, but the
indicator takes infinite values outside the feasible set. The Lipschitz
function class of that stochastic bound does not include it.
Alternatively, a projection can be read from the gradient of squared
distance. A lower bound over a broad class of smooth objectives
does not by itself hold on that special family. The shrinking balls
here give exact agreement of projection vectors and an explicit list
bound for each query at any distance.

\stephead{Kashin representations.}
Small frame coefficients and iterative truncation are central to
Lyubarskii and Vershynin~\cite[Observation~2.3 and Theorem~3.5]{lv}.
Studer et al.~\cite{stud} study minimum-maximum entry representations
and their dual problems. Saha, Pilanci and Goldsmith~\cite[Theorem~1]{dsc}
bound the vector error of democratic source coding with scalar
quantization. The alternating sign steps of Cherniuk et al.%
~\cite[§4.2]{chern} concern a structured pair of bases.
The earlier article~\cite{litvak} studies their decay and edits to a
Walsh mask. The present decoder uses an integer argument for a projection.
In our setting a single bound on $\op{QX}$ couples all columns.
The factor five compares with what is possible for the \emph{given}
frame and input. It does not assert that a particular frame has
a small uniform Kashin constant.

\stephead{Consequences and limits.}
For a hidden convex set, an exponential increase in the size of a
batch can replace a linear number of bits. The sharp dependence on a
growing number of rounds remains open here. For a public frame, the
coefficient scheme reaches the volume bound up to an additive $O(Nm)$
bits at fixed positive kernel budget. This identifies the leading
precision term when $d/N$ stays bounded away from zero and
$\epsilon$ tends to zero. It does not identify the best constant at
a fixed bit rate. Whether the bound at the shrinking kernel budget
can retain both the pointwise guarantee and an explicit decoder with a single
clipping operation and no table is a separate question.

\clearpage
\section{Scope of the proofs and reproducibility}\label{sec:formal}
The ancillary directory \texttt{anc} contains a standalone Lean 4.37.1
project with Mathlib pinned to the revision
\begin{center}
{\small\texttt{58f6e1abecd1dd1ec62c854c5c1d0aa266502bcf}.}
\end{center}
The theorem names below are relative to the namespace \lean{Advice}.
For finite arrays, \lean{Box} bounds every absolute entry while
\lean{OpLE} tests every input vector. The ambient Euclidean norm on a
matrix indexed by pairs is its Frobenius norm.

\begin{center}
\small
\begin{tabular}{@{}p{.405\linewidth}p{.545\linewidth}@{}}
\toprule
\textbf{Statement} & \textbf{Declarations}\\
\midrule
Integer search and failure &
\lean{Upper.exact\_success}, \lean{Upper.robust\_success},
\lean{Upper.exact\_failure}, \lean{Upper.robust\_failure}\\[3pt]
Theorem~\ref{thm:access} &
\lean{advice\_upper}, \lean{advice\_lower},
\lean{randomized\_lower}\\[3pt]
Adaptive counting and geometry &
\lean{Play.randomized}, \lean{Walk.projection\_exceptions},
\lean{Blocks.target}\\[3pt]
Matrix search and rounding &
\lean{proj\_frameSet}, \lean{Scale.adaptive},
\lean{Round.rounding}\\[3pt]
Theorem~\ref{thm:matrix} &
\lean{relative\_codec}, \lean{pointwise\_boundary\_codec}\\[3pt]
Volume and covering &
\lean{volume\_lower}, \lean{cover\_body},
\lean{point\_centers}\\[3pt]
Theorem~\ref{thm:law} &
\lean{boundary\_law}, with a Boolean parameter for the synthesis cap\\
\bottomrule
\end{tabular}
\end{center}

The finite bounds are formalized as alphabet cardinalities.
The bit statements use the elementary conversion from a set of $l$
messages to $\lceil\log_2 l\rceil$ fixed bits. The matrix theorems
quantify over all feasible competitors, avoiding an assumption that
an optimal representation is provided to the encoder.
The formal code gives mathematical maps on reals. The projection counts
do not bound bit complexity, the cost of finding a successful simultaneous
rounding, or the storage required for a table of centres.

\stephead{Checking the archive.}
The 49 Lean source files were compiled from a fresh extraction
against the pinned libraries. The audit prints dependencies for 32
declarations. The only logical dependencies reported were
\lean{propext}, \lean{Classical.choice} and \lean{Quot.sound}.
From the extracted Lean project, the reproduction commands are
\begin{Verbatim}
lake update
lake exe cache get
lake build
lake env lean Advice/Audit.lean
\end{Verbatim}
The clean check used direct Lean invocations in dependency order
with the external libraries already installed.

\stephead{Methodology.}
Ivan Litvak is the responsible submitting contributor.
Codex worked on the mathematical arguments, literature comparisons,
formal statements, proofs, typesetting and illustrations.
Three Light assistants carried out most of the Lean development.
Their recorded active times add to 5,083 seconds, including overlap.
They account for 400,492 uncached input and 139,097 output tokens in
the abstract's totals. The remaining counts are for the coordinating
Persistent session in that interval. Complete project totals are unknown.

\end{document}